\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=6.5in,vmargin=28.5mm,hcentering]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{booktabs,needspace,graphicx}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{26,64,108}
\usepackage[colorlinks,linkcolor=linkblue,citecolor=black,urlcolor=linkblue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\newtheorem*{informallower}{\hyperref[thm:lower]{Theorem~\ref*{thm:lower}}}
\newtheorem*{maintheorem}{\hyperref[thm:menu]{Theorem~\ref*{thm:menu}}}
\newtheorem*{informalalgorithm}{\hyperref[thm:computation]{Theorem~\ref*{thm:computation}}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Rev}{\operatorname{Rev}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\technique}[1]{\textbf{#1}}
\newcounter{proofstep}[subsection]
\newcommand{\proofstep}[1]{%
  \par\Needspace{4\baselineskip}\smallskip\noindent\refstepcounter{proofstep}%
  \textbf{Step~\theproofstep.} \textit{#1.}\enspace\ignorespaces}
\numberwithin{equation}{section}
\hypersetup{pdfkeywords={Unit-demand auctions, menu complexity, revenue maximization, PTAS},pdfauthor={Tingyi Lin, Yichen Shi, Hongrui Xie},pdftitle={Polynomial-Size Menus and a PTAS for a Unit-Demand Buyer}}

\begin{document}

\title{\vspace*{7pt}Polynomial-Size Menus and a PTAS for a Unit-Demand Buyer}
\author{%
  \Large Tingyi Lin\thanks{Tropic Research Institute and UIUC.
    \texttt{tingyi3 [at] illinois [dot] edu}}
  \and
  \Large Yichen Shi\thanks{Zhongnan University of Economics and Law.
    \texttt{shiyichen [at] stu [dot] zuel [dot] edu [dot] cn}}
  \and
  \Large Hongrui Xie\thanks{Marshall School of Business, University of Southern California.
    \texttt{hongruix [at] usc [dot] edu}}}
\date{}
\maketitle

\vspace{15pt}
\begin{abstract}
How many options does a seller need to earn 99\% of the
optimal revenue from a buyer who wants at most one item?
A \emph{menu} lists lotteries and their prices. Exact optimization
can require exponentially many options. In our model the values
are independent, may have different distributions and can be
unbounded. For any fixed fraction of the optimum below one,
polynomially many options suffice, each involving only a
constant number of items.

A buyer who wants just one item can require a much longer menu
than an \emph{additive} buyer, who values a set at the sum of
its item values. At 99\% revenue, linear size suffices for an
additive buyer with independent values~\cite[Theorem~1]{lsx26}. For a buyer who wants one
item, the required menu size can grow as the seventh power of the
number of items, even when all values have the same distribution
on three points.

For distributions specified by finite lists of rational values
and probabilities, we give a polynomial-time approximation scheme
(PTAS). The algorithm is deterministic and lists the entire menu.
These results answer the questions of Kothari et
al.~\cite[Section~1.7]{kms19} for a single unit-demand buyer.
\end{abstract}

\section{Introduction}\label{sec:introduction}

A seller displays twenty books. For \textdollar8 the buyer can
choose any ten and receive one of the ten uniformly at random.
One sentence describes the offer. The buyer has \(184{,}756\)
different lotteries to choose from. How many options does the seller
need to earn 99\% of the optimal expected revenue? Can the
seller list them all in polynomial time?

A buyer with \emph{unit demand} wants at most one of \(m\) items.
The item values are nonnegative and independent. The seller knows
their distributions. Only the buyer sees the values. Each option on the seller's
menu specifies a price and a probability of receiving each
item. The probabilities sum to at most one. The buyer maximizes
\emph{utility}, the expected value of the lottery less its price,
breaking ties in favor of the higher price. We count every option, including
\emph{exit}, the option of paying nothing and receiving nothing.

Our benchmark is the supremum of expected revenue over all
randomized mechanisms in which the buyer can exit and finds it optimal
to report the values truthfully. Chen~et~al.~\cite[Theorem~I.1]{chen15}
give instances in which every optimal menu has exponentially many
options. Each item has two possible values. All but one of the items
have the same distribution.

Fix the number of items and a target such as 99\% of optimal
revenue. Kothari et al.~\cite[Theorem~4.1]{kms19} give a finite
bound on menu size that holds across distributions. How fast must it grow with the
number of items? Kothari et al.\ count one representative for
each family of options obtained by permuting the items. One
representative covers all the lotteries in our example. They
give quasipolynomial bounds on the number of representatives
and on the time to find a near-optimal mechanism~\cite[Theorem~4.5]{kms19}.
For a single buyer with
unit demand, they ask whether both bounds can be made polynomial
and what size suffices when every option counts~\cite[Section~1.7]{kms19}.

\subsection{Our Results}\label{sec:results}

The \emph{loss} \(\varepsilon\) is the fraction of optimal revenue
the seller can afford to forgo. We allow different distributions
and unbounded values. One constant \(C_\varepsilon\) bounds both
the degree of the menu size in \(m\) and the number of items per
lottery. We use \(\log\) for the natural logarithm.

\smallskip
\begingroup
\setlength{\fboxrule}{.55pt}
\setlength{\fboxsep}{8pt}
\noindent\fbox{%
\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\begin{maintheorem}[\textbf{Main Theorem}, informal, Section~\ref{sec:main}]
For each \(0<\varepsilon<1\) there is a constant \(C_\varepsilon\)
such that for every \(m\) and all independent item values in our model,
a menu of at most \((m+1)^{C_\varepsilon}\) options
earns at least \(1-\varepsilon\) times optimal revenue.
Each lottery involves at most \(C_\varepsilon\) items.
\end{maintheorem}

\begin{informallower}[Lower bound, informal, Section~\ref{sec:lower}]
Even when all values are independent with the same distribution
on three fixed points, 99\% revenue can require \(\Theta(m^7)\) options, including
\(\Omega(m^7)\) lotteries involving at least seven items each.
The probabilities may depend on \(m\).
As \(\varepsilon\) falls, the degree required in \(m\) grows at least as
fast as \(\varepsilon^{-2/3}\log^{1/3}(1/\varepsilon)\)
in the worst case.
\end{informallower}

\begin{informalalgorithm}[Algorithm, informal, Section~\ref{sec:algorithm}]
Fix a rational loss \(0<\varepsilon<1\). Given a finite list
of rational values and probabilities for each independent item,
a deterministic algorithm outputs a menu as in Theorem~\ref{thm:menu}
in time polynomial in the total bit length of the lists.
\end{informalalgorithm}
\end{minipage}}\par
\endgroup\vspace{4pt}

\noindent
For independent values with identical distributions,
Theorem~\ref{thm:iid} in Section~\ref{sec:iid} gives
\(C_\varepsilon=O(\varepsilon^{-4})\) for both bounds in
Theorem~\ref{thm:menu}.

Here is the main idea behind Theorem~\ref{thm:menu}. Suppose at
most one book is worth \textdollar100 and the rest are worth at
most \textdollar10. To keep the menu short, the seller lets the
buyer name the valuable book and offers a half chance of it.
A buyer with no such book might claim one and name a favorite.
We compare the short menu with a near-optimal menu of any length,
where the half chance goes to one particular book and a false claim
does not pay. If that book is worth exactly \textdollar10, letting
the buyer move the chance to a favorite adds nothing. The same book
works for every claim the buyer might make, even when the
distributions differ.

\subsection{Why the Results Matter}\label{sec:meaning}

A buyer who wants one book can require a longer menu than a
buyer who would like to buy the whole shelf. An additive
buyer values a set at the sum of its item values. At 99\%
revenue, the worst-case minimum for such a buyer with independent
values is \(0.99m+o(m)\) options~\cite[Theorem~1]{lsx26}.
For a buyer who wants just one book, Theorem~\ref{thm:lower}
gives a seventh-power lower bound at the same target.

Why can wanting less require more options? A large chance of
getting a book cheaply limits what the seller can charge for
certainty when that book is valuable. Suppose the seller limits
each book's chance to one seventh at low prices. To be sure of
getting a book they like, the buyer must then name at least
seven acceptable books. Different buyers want different sets.
An additive buyer can receive several books at once, so the
delivery probabilities need not sum to at most one.

\paragraph{Counting options.}
Double the catalogue from twenty books to forty. Choosing
twenty of the forty gives more than \(100\) billion lotteries.
For any two of these lotteries, some permutation of
the catalogue maps one to the other. The \emph{symmetric menu
complexity} of Kothari et al.~\cite[Definition~2.4]{kms19}
counts the whole family once. The weak version in their
Theorem~4.5 allows a different group of permutations for each
family. The strong version uses one group throughout. Taking
just the identity permutation shows that Theorem~\ref{thm:menu}
bounds both.

Permuting the catalogue preserves the number of books in each lottery.
In all sufficiently large catalogues in the family of
Theorem~\ref{thm:lower}, part~1, no menu restricted to six
books per lottery reaches 99\%, however
many lotteries it lists. The proof allows the seller to treat
every book differently.

On the same instances the symmetric algorithm of Kothari et al.~\cite[Theorem~9.1]{kms19} finds an
exact optimum in polynomial time using \(O(m^3)\) representatives.
We apply their result to identically distributed items with three
values each, taking revenue as the only objective. Three is the smallest
number of values for which a superlinear menu can be necessary
under independent, identical marginals. With two values, item
prices attain the optimum by Chen et al.~\cite[Theorem~I.2]{chen15}.

Kothari et al.~\cite[Open Question~1]{kms19} ask,
\begin{quote}
Does there exist a polynomial-time (respectively, polynomial symmetric
menu complexity) approximation scheme for a single unit-demand buyer
over independent items?
\end{quote}
When the input lists every possible value vector and its
probability, Briest et al.~\cite[Theorem~3.1]{bckw15} solve the
problem exactly by linear programming. Their program assigns an
option to each vector and compares every pair. With two possible
values per item, the seller reads \(2m\) entries in the individual
lists but faces \(2^m\) vectors. The PTAS in
Theorem~\ref{thm:computation} reads the individual
lists and writes down the entire menu.

Without lotteries the menu can be very short. Posting a price for
each item gives the buyer just \(m\) ways to buy. Bowers et al.~\cite[Corollary~38]{bgpt25}
give a PTAS for the best such prices with independent, finitely
supported values. In a two-item example with independent,
identically distributed values, Chawla et al.~\cite{cms15}
show that even the best item prices can earn less than \(88\%\)
of the optimal lottery revenue~\cite[Corollary~2(ii)]{jl26}.
At a target of 99\% the seller may need to offer lotteries.

\Needspace{12\baselineskip}
\subsection{Which Books Must the Buyer Name?}\label{sec:ideas}

Suppose many books are worth \textdollar10 to the buyer and
the rest are worth less. Occasionally one book is worth
\textdollar100. The seller wants to give that book a
half chance of delivery. Giving even three books a half chance
each would require a total probability of \(3/2\).
The seller can let the buyer name one book. What stops a buyer
who has no \textdollar100 book from claiming one and naming a
favorite \textdollar10 book?

We start from a near-optimal menu that may be very long. In it one
particular book has the half chance, and a false claim does not
pay. If that book is worth less than \textdollar10, naming a
favorite instead makes the claim more attractive. We show how to
choose a book worth exactly \textdollar10 when no book is worth
\textdollar100 and use the same choice for every claim the buyer
might make, even when the distributions differ.

\paragraph{When books are interchangeable.}
For identical distributions we can sort the buyer's values and
keep the favorite book separate. Starting at the second rank,
the average over a long list of favorites varies little across
buyers. We can therefore shorten the list and adjust the chance
of delivery.

\paragraph{When books have different distributions.}
For identically distributed items, Kothari et al.~\cite[Theorem~4.4]{kms19}
already give a PTAS. When the distributions differ, their algorithm
takes quasipolynomial time. It creates
symmetry by truncating large values and rounding values and
probabilities. At fixed loss, each item has a constant number
of positive rounded values. Each can occur with one of
\(O_\varepsilon(\log(m+1))\) probabilities. A subscript on an
asymptotic bound lists the parameters on which the constant may depend.
Grouping items by their rounded distributions and by rounded estimates of the
revenue from high prices leaves at most
\((1+\log m)^{O_\varepsilon(1)}\) classes~\cite[Proposition~9.8]{kms19}.
The algorithm of Daskalakis and Weinberg~\cite{dw12} for symmetric
instances counts how many items in each class take each value.
There are polynomially many count vectors per class. Multiplying
across classes puts the number
of classes in the exponent of \(m\)~\cite[Theorem~9.1]{kms19}.

We keep each item's own distribution over rounded values.
We index an option by a few items and their rounded values.
If the option also offers a uniform lottery over a few more
items, we list those items too. To keep this list short, we assign
each item one of the rounded values, its \emph{level}, or ask the
buyer to report its value in full. In the example, the level is
\textdollar10. At each level we bound the expected number of
items worth more than their assigned level by a constant.
At fixed loss there are also only constantly many rounded values.
Thus only rarely does the buyer need to name more than a constant
number of items worth more than their levels.

\paragraph{Two prices.}
Book~1 is worth either \textdollar10 or \textdollar100.
Book~2 is worth \textdollar6. No other book is worth more than
\textdollar10.
We keep another book worth \textdollar10 in both cases
in reserve. Consider two options. For \textdollar4
the buyer gets a \(20\%\) chance of Book~1 and a \(50\%\) chance
of Book~2. For \textdollar9 the buyer gets Book~1 or Book~2
with equal probability.

We keep both prices. The \textdollar4 option now gives a \(50\%\)
chance of the reserve book. For \textdollar9 we give a \(50\%\) chance of a
book of the buyer's choice and a \(30\%\) chance of the reserve
book. We list a separate option for each choice of book. Any
remaining probability gives the buyer nothing.

\begin{table}[!htb]
\centering
\caption{The buyer's utility in dollars. Each entry gives the best
utility at the indicated price and value of Book~1. Bold entries mark the buyer's choice.}
\label{tab:choices}
\medskip
\renewcommand{\arraystretch}{1.12}
\begin{tabular*}{.88\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}
\toprule
& \multicolumn{2}{c}{Original menu} & \multicolumn{2}{c}{New menu}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
Value of Book~1 & \textdollar4 & \textdollar9 & \textdollar4 & \textdollar9\\
\midrule
\textdollar10  & \textbf{1} & \(-1\) & \textbf{1} & \(-1\)\\
\textdollar100 & \(19\) & \textbf{44} & \(1\) & \textbf{44}\\
\bottomrule
\end{tabular*}
\end{table}

Only one entry changes in Table~\ref{tab:choices}. If Book~1
is worth \textdollar10, the buyer still gets \textdollar1 in utility at the
lower price. Even the best choice of book at the higher price
still gives a dollar less in utility than exit. If Book~1 is
worth \textdollar100, naming it gives the same \textdollar44 in utility
as before. The utility from concealing the high value falls from \textdollar19 to \textdollar1.
In both cases the buyer pays the same price as before.

The half chance of Book~2 was worth \textdollar3. A \(30\%\)
chance of the reserve book delivers the same value.
Replacing any chance of a book worth at most
\textdollar10 in this way uses no more probability than the original
lottery. The new probabilities still sum to at most one.

The seller may not know which book will be worth \textdollar10.
Instead we set aside a collection of books and let the buyer
choose a fixed number of them. We call a uniform lottery over
the chosen books a \emph{reserve draw}. For example, two books
split a \(30\%\) chance into \(15\%\) each. We list each choice
separately. With high probability the buyer can fill the reserve
draw with books worth \textdollar10 and none of the books set aside
is worth more.

\paragraph{Choosing a stand-in for Book~1.}
Suppose Book~1 had been worth \textdollar6 when low. Naming
a \textdollar10 book would raise the utility of the \textdollar9
option by \textdollar2. To prevent this increase we start
Book~1 at exactly \textdollar10.

Put some books with level \textdollar10 in one group. Each book
can be worth at most \textdollar10 or exactly \textdollar100.
We keep the sum of the probabilities of a \textdollar100 value
small, so two such values in one group are unlikely.
We choose a book to play the role of Book~1 with probability
proportional to its chance of being worth \textdollar100.
We set its initial value to \textdollar10 and sample the other
values independently conditional on each being at most
\textdollar10. This choice of book and initial values is the
\emph{common draw} used for every report. Independently, the
chosen book rises to \textdollar100 with probability equal to
the sum we just bounded.

If the buyer reports a \textdollar100 book, we let the buyer name
any book in the group (Figure~\ref{fig:draw}). When all values
are at most \textdollar10,
the best book the buyer can name is worth exactly \textdollar10,
just as much as the chosen book. For each common draw, truthful
reporting preserves utility and no false report becomes more
attractive. We can therefore compare all reports before averaging
over the common draw.

The common draw gave each item in a group the same delivery
probability in our work on additive buyers~\cite[Sections~5 and~6]{lsx26},
whereas here the buyer names one item to receive that probability.

\begin{figure}[!hbt]
\centering
\includegraphics{figures/common-draw.pdf}
\caption{In both panels Book~1 starts at \textdollar10 and is the
only book that can rise to \textdollar100. Each arrow tracks the
probability assigned to Book~1 in Table~\ref{tab:choices}.
In (a) the buyer can name Book~3, also worth \textdollar10.
In (b) hiding the high value moves that probability to the reserve
book. In both cases the chance of Book~2 contributes a further
\(30\%\) to the reserve.}
\label{fig:draw}
\end{figure}

Requiring the chosen book to be worth \textdollar10 can change
the distribution. To bound the change, we keep each book's
chance of being chosen small compared with its chance of being
worth exactly \textdollar10 conditional on being worth at most
\textdollar10. If each of these probabilities is constant across books,
the bound improves as the expected number of books worth
exactly \textdollar10 grows.

\paragraph{Finding the menu without finding the groups.}
When every item has its own distribution, we look for levels like
\textdollar10 one at a time. We round bounded values to a finite
grid and work down from the top. An item qualifies at a level if it
has a positive chance of being worth exactly that amount and
at most a small fraction of that chance of being worth more.
If the expected number of qualifying items worth exactly that
amount reaches a threshold, we assign all qualifying items to
the level and remove them from consideration.

At every step the expected number of remaining items that reach
the current level stays bounded. None can exceed the top level.
Exceeding a lower level means reaching the preceding one, a count
we have already bounded in expectation. Among the qualifying items
left over, the expected number worth exactly the current level is
below the threshold. For each item that fails to qualify, the
probability of equality is at most a fixed multiple of the
probability of exceeding the level. At zero every item reaches the
level, so only a constant number of unassigned items remain.

When needed, we take the reserve from the highest assigned level.
A report lists the values of all unassigned items and of at most
a constant number of items above their levels outside the reserve.
We value each unlisted item outside the reserve at its assigned level.
Since the grid has constant size, there are polynomially many reports.

A linear program offers one option per report and compares every
pair of reports. Each option can deliver only a listed item or
a reserve draw. Listing every choice of a fixed number
of reserve items still leaves a polynomial menu.

The groups in our proof depend in part on the largest probability
with which a near-optimal menu can deliver each item. The seller
does not need to find these groups because only the proof uses them.
The seller can write down the program from the item distributions
and the assigned levels.

\paragraph{Why the seller may need many lotteries.}
Suppose each book is usually worth nothing, occasionally a
dollar and very rarely much more. For one dollar the seller
offers an equal chance of either of two books of the buyer's
choice. For fifty cents the buyer can also take a half chance
of any one book. With two books worth a dollar each and no
higher value, the buyer pays the full dollar. If just one book
has a high value, the seller can still charge about half that
value for certainty. Offering every pair takes
quadratically many options.

Could the seller save options by giving a few books higher
delivery probabilities at low prices? These are precisely the
books for which the seller then loses revenue at high prices.
In Section~\ref{sec:lower} we order books by these probabilities
and find how many the seller should include in the low-price offers.

\paragraph{Large values.}
A finite grid cannot cover values without an upper bound, so we
treat large values separately. Suppose a low-priced lottery gives
a \(90\%\) chance of one book. A buyer who values only that book gains just \(10\%\) of
its value from getting it for sure. The seller can still earn
revenue by selling that remaining chance at a high price.

Kothari et al.~\cite[Theorem~3.1]{kms19} reduce unbounded values
to a bounded range with one possible value above it. Their
objective credits the seller for the probability left to sell
at high prices~\cite[Definitions~6.4 and~6.5]{kms19}.
We use this credit to choose the low prices and the delivery
probabilities together. We then add a separate offer for each
item with enough probability left to sell.

To see why this works, consider a buyer with one exceptionally
valuable book. All the other books together contribute at most
the second-highest value to any lottery. Independence makes it
unlikely that two values are exceptionally high at once. In
Section~\ref{sec:tail} we use this observation to adapt the
payment bound of~\cite[Lemma~7]{lsx26}, even when individual
values have infinite means. Section~\ref{sec:combine} shows how
to choose the cutoff and uses the price discount of Kothari
et al.~\cite[proof of Proposition~7.5]{kms19} to control the
effect of rounding below it.

\subsection{Related Work}\label{sec:related}

\paragraph{Gains from lotteries.}
A buyer who values two substitutes almost equally gives up
little by taking an equal chance of receiving either one.
Thanassoulis~\cite[Theorem~1 and (8)]{th04} studies when a small
discount on this lottery raises profits. Let \(v_{\min}\) be
the lower endpoint of a uniform distribution of width one.
For two independent draws from it, Pavlov~\cite[Example~1]{pav11}
finds that a common price is optimal for \(0\le v_{\min}\le1\).
For \(v_{\min}>1\) his optimal menu also offers lotteries. Thirumulanathan et
al.~\cite[Theorem~12]{tsn19} characterize the optimum when the
two uniform distributions share a lower endpoint but may have
different widths. For \(m\ge2\) items with independent values
uniform on \([v_{\min},v_{\min}+1]\), Hashimoto et al.~\cite[Theorem~2]{hkn26}
give the exact threshold for optimality of a common price.

\paragraph{Opaque products.}
Elmachtoub and Hamilton~\cite[Sections~2.1 and~2.2]{eh21}
study offers in which the buyer chooses a set and learns which
item will be delivered only after buying. Sets of the same size
have the same price. Their risk-neutral buyer believes that
each item in the set is equally likely. In the bookstore example
the seller commits to these probabilities. Our lower bound
allows arbitrary probabilities and prices.

\paragraph{Computing item prices.}
For independent values, Chawla et al.~\cite[Sections~3 and~4]{chk07}
give a constant-factor approximation to the best item pricing.
Chawla et al.~\cite[Section~1]{chms10} improve the approximation
factor. For distributions with densities, the hazard rate at
a value is the density divided by the probability of reaching
that value. Cai and Daskalakis~\cite[Theorems~3 and~4]{cd11}
give a PTAS when each hazard rate is nondecreasing. They obtain
a quasipolynomial scheme when the value minus the reciprocal
hazard rate is nondecreasing. Bowers et al.~\cite[Corollary~38]{bgpt25}
allow arbitrary independent distributions on finite sets. For exact optimization,
Chen et al.~\cite[Theorems~2 and~3]{cdpsy18} show that two values
per item permit polynomial time and three suffice for NP-hardness.
With lotteries, even two values per item suffice for the exponential
menu lower bound in~\cite[Theorem~I.1]{chen15}.

\paragraph{Menu size and communication.}
Hart and Nisan~\cite[Section~3.2]{hn19} measure complexity by
counting the distinct outcomes a buyer can select. They omit
exit, which we count once. With a publicly known
menu, the buyer can specify a choice by sending its index.
For a unit-demand buyer with independent bounded values, Rubinstein
and Zhao~\cite[Theorem~5.1]{rz21} obtain near-optimal revenue with
a randomized protocol using polylogarithmically many bits in
expectation. Such a protocol can elicit the buyer's choices as
the protocol reveals its random choices. Theorem~\ref{thm:menu} lets the buyer
select the entire lottery in advance with \(O_\varepsilon(\log(m+1))\)
bits.

\paragraph{Repeated purchases.}
Briest et al.~\cite[Section~2]{bckw15} study buyers
who may purchase several lotteries and keep their favorite
outcome. Against the best mechanism allowing repeated purchases,
Chawla et al.~\cite[Theorem~4.2]{ctt20} show that
\((m/\varepsilon)^{O(m)}\) options suffice for a
\(1-\varepsilon\) approximation under unit demand, allowing
arbitrary correlations. They count the options on the list,
which the buyer can combine into many more outcomes.

\paragraph{Additive buyers.}
With independent values, Babaioff et al.~\cite[Theorem~1.1
and Open Problem~1.6]{bgn17} gave an exponential bound on menu
size and asked whether a polynomial bound suffices. Our earlier
work~\cite[Theorems~1 and~2]{lsx26} gives a linear bound and an
algorithm whose polynomial degree is independent of the loss.
Theorem~\ref{thm:lower} rules out both guarantees for unit demand
when the seller lists every option.

\section{Model}\label{sec:model}

The seller knows the distribution of the values of \(m\ge1\)
items and commits to a menu. Only the buyer sees the realized
values. The buyer chooses the option with the highest expected
value less its price, pays that price, and receives the outcome
of the lottery run by the seller. At the lower price in the
original menu of Table~\ref{tab:choices}, the seller collects
four dollars even if the lottery delivers nothing.

Index the items by \([m]=\{1,\ldots,m\}\). Write \(V=(V_1,\ldots,V_m)\)
for the vector of random item values and \(v=(v_1,\ldots,v_m)\)
for a realization, the buyer's type. The \(V_i\) are independent,
nonnegative and finite almost surely. We allow atoms and unbounded support.
In the bookstore, independence means that learning how much
the buyer values one book tells the seller nothing about the
values of the others. Separate interests in unrelated subjects
could fit this assumption. A common taste for one author could
violate it.
Conditioning all values to lie below a threshold preserves
independence whenever this event has positive probability.
Without independence, even describing a near-optimal mechanism
can require exponentially many bits on a bounded value domain
\cite[Theorem~1.4]{dhn14}.

The buyer is risk neutral and values a set at the largest value of
an item in it, with value zero for the empty set. Risk neutrality
lets us replace a half chance of a six-dollar book by a 30\%
chance of a ten-dollar book without changing the buyer's utility.

An option \((x,p)\) specifies an allocation vector \(x=(x_i)_{i\in[m]}\)
and a price \(p\). The probability \(x_i\) of receiving item \(i\)
is nonnegative and \(\sum_i x_i\le1\). The remaining probability
delivers nothing. At type \(v\), the
lottery has \emph{gross value} \(v\cdot x\), its expected value
before payment. The buyer maximizes utility \(v\cdot x-p\),
breaking ties in favor of a higher price and any remaining
ties by a fixed order. A finite menu \(M\)
includes the option \((0,0)\), which we call \emph{exit}, and
has nonnegative prices. If a purchase ties with exit for best
utility, the buyer pays at least the price of that purchase.
For example, a buyer offered only one book at a price equal to
its positive value buys it. This convention matters for distributions
with atoms.
The size \(|M|\) counts all distinct options, including exit.
The support of an option is the set \(\supp(x)=\{i:x_i>0\}\)
of items it can deliver.

Write \(p_M(v)\) for the price the buyer pays at type \(v\) and
\(\Rev_V(M)\) for the seller's expected revenue under \(V\).
The \emph{delivery cap} \(a_i(M)\) is the largest chance of
receiving \(i\) in any option. Thus
\[
 \Rev_V(M)=\E[p_M(V)],\qquad a_i(M)=\max_{(x,p)\in M}x_i .
\]
The subscript on \(\Rev\) always specifies the random value vector.
In Table~\ref{tab:choices} the original menu gives Book~1 a cap
of one half. When it is worth ten dollars, the four-dollar option
has gross value five dollars and gives one dollar of utility.

\paragraph{The benchmark.}
Let \(R\) be the supremum of expected payments over incentive-compatible,
individually rational mechanisms. Incentive compatibility means
that each type weakly prefers its own report to every alternative.
Individual rationality means that truthful reporting gives every
type nonnegative expected utility.
We assume \(0<R<\infty\). Exit alone suffices when \(R=0\).
If \(R=\infty\), every finite menu has a highest price and hence
finite revenue. A single item with \(\Pr(V_1\ge y)=y^{-1/2}\) for
\(y\ge1\) already gives this case.

\paragraph{Why finite menus suffice.}\label{sec:finite}
We will use
\begin{equation}\label{eq:finite}
 R=\sup_{M\text{ finite}}\Rev_V(M).
\end{equation}
An arbitrary mechanism may subsidize some reports, and a
supremum over infinitely many options need not be attained.
In Appendix~\ref{app:finite} we discount finite lists of options
and take the limit only after the buyer has chosen.

\paragraph{Inputs.}
For computation, the marginal distribution of each \(V_i\) is
given by a list of rational values and rational probabilities,
with numerators and denominators encoded in binary. Input length counts
all the bits in the lists and in the rational loss \(\varepsilon\).
An explicit menu gives a rational price and a rational allocation
vector for every option.

\section{A Polynomial Upper Bound}\label{sec:main}

At any fixed loss a polynomial number of options suffices.
The seller can also bound the number of items in each lottery
independently of the size of the catalogue.

\begin{theorem}[\textbf{Main Theorem}]\label{thm:menu}
For every \(0<\varepsilon<1\) there is an integer \(C_\varepsilon\)
such that for every \(m\) and all independent item values
\(V_1,\ldots,V_m\) satisfying the assumptions of Section~\ref{sec:model},
there is a finite menu \(M\) with
\[
 \Rev_V(M)\ge(1-\varepsilon)R,\qquad
 |M|\le(m+1)^{C_\varepsilon},\qquad
 |\supp(x)|\le C_\varepsilon\quad\text{for all }(x,p)\in M.
\]
For rational \(\varepsilon\) the constant is computable.
\end{theorem}

The degree \(C_\varepsilon\) in our construction is large.
Section~\ref{sec:count}
gives an explicit choice satisfying
\[
 C_\varepsilon\le
 \exp\!\Big(\exp\!\big(\exp(O(\varepsilon^{-1}\log(1/\varepsilon)))\big)\Big)
 \qquad(\varepsilon\downarrow0).
\]
This triply exponential upper bound comes from working down a
fine grid of values. We discuss the scale at \(99\%\) revenue
in Section~\ref{sec:discussion}. With identical distributions
we obtain the smaller bound \(O(\varepsilon^{-4})\) by ordering
the buyer's values in Theorem~\ref{thm:iid}.

Which items should appear in a lottery? If many items are worth
ten dollars, it may suffice to offer a lottery over a few of
them. An item worth a hundred dollars calls for different
treatment. We let the buyer identify that item. The difficulty is
to make the distinction without knowing the values.

We first work on a finite grid. We assign each item a level or
set it aside to be reported in full. A report names only a few
items above their levels. We compare the resulting menu with an
arbitrary menu, keeping track of each item's delivery cap.
Section~\ref{sec:tail} explains why we need these caps when we
return to unbounded values. We prove Theorem~\ref{thm:menu}
in Section~\ref{sec:combine}.

The same argument also shortens a given menu with a price
ceiling while allowing only a small increase in each delivery
cap. We state and prove this guarantee in
Appendix~\ref{sec:compression}.

\subsection{What the buyer reports}\label{sec:reports}

Let \(X=(X_i)_{i\in[m]}\) be the buyer's random values on a common
finite grid \(\mathcal V\subset[0,\infty)\) containing zero.
The coordinates are independent. Write \(J=|\mathcal V|\) for the
number of grid points and \(L>0\) for the price ceiling.
Fix tolerances \(0<\beta,\delta<1\). We use \(\beta\) to bound
errors in event probabilities and \(\delta\) to bound the increase
in each delivery cap.

We partition \([m]\) into three sets. The buyer reports the value
of every item in \(E\). From the reserve \(A\) the buyer names
\(k_*=\ceil{1/\delta}\) items for a uniform draw, so each has
probability at most \(\delta\). Each remaining item
\(i\in U=[m]\setminus(E\cup A)\) has a level \(b_i\in\mathcal V\).
We distinguish a value exactly at the level, \(X_i=b_i\),
from a value strictly above it, \(X_i>b_i\).

We represent the reserve draw by one auxiliary item \(*\) of
fixed value \(b_*\in\mathcal V\), at least as large as every
\(b_i\) in \(U\). Giving the buyer a chance of this item means
giving the same chance of a reserve draw. In the bookstore,
a \(30\%\) chance of \(*\) at \(b_*=10\) is worth three dollars.
The reserve contains at least \(k_*\) items when \(b_*>0\).

We use one convention throughout. If \(b_*=0\), the reserve
is empty, the auxiliary item receives zero probability, and
we omit the reserve draw and its requirements. Any probability
that would move to the auxiliary item is dropped. All values
being replaced are then zero.

The map \(\Phi\) converts \(X\) into the buyer's report \(W\).
Its coordinates are indexed by \(E\cup U\cup\{*\}\). We set
\begin{equation}\label{eq:report}
 W=\Phi(X),\qquad
 W_i=X_i\ (i\in E),\qquad
 W_i=\max\{X_i,b_i\}\ (i\in U),\qquad W_*=b_* .
\end{equation}
For any report \(w\) of this form, let \(S(w)=\{i\in U:w_i>b_i\}\)
be the items above their levels. Listing the items in \(E\cup S(w)\)
and their values determines all of \(w\). We limit the number
of items in \(S(w)\) to an integer \(K\ge0\). The set of reports
we keep is
\[
 \mathcal W=\{w:\Pr(W=w)>0,\ |S(w)|\le K\}.
\]
We keep their original probabilities, so the total mass can be
less than one.

\begin{figure}[!hb]
\centering
\includegraphics{figures/short-report.pdf}
\caption{Items 1 and 2 are always reported. Only items 4 and 7
exceed their levels in \(U\). The dark segments show the chances
of receiving the four reported items. The two outlined reserve
items, each worth \(b_*=10\), split the \(30\%\) probability of
the auxiliary item. The last segment \(\varnothing\) gives no delivery.}
\label{fig:report}
\end{figure}

\subsection{The constraints}\label{sec:program}

For each \(w\in\mathcal W\) the linear program chooses a delivery
probability \(q_i^w\) for each \(i\in E\cup U\cup\{*\}\) and a
price \(P^w\). In the allocation vector \(q^w\), the entry
\(q_*^w\) is the probability of a reserve draw. Only listed items
and the auxiliary item can receive positive probability
(Figure~\ref{fig:report}). The program also chooses a vector
\(c=(c_i)_{i\in[m]}\in[0,1]^m\) of upper bounds on delivery caps.
The actual cap of item \(i\) may be smaller than \(c_i\).
For each report \(w\) we require
\begin{equation}\label{eq:constraints}
\begin{aligned}
 &q^w\ge0,\quad \sum_i q_i^w\le1,\quad 0\le P^w\le L,\quad
      \supp(q^w)\subseteq E\cup S(w)\cup\{*\},\\
 &q_i^w\le c_i\quad(i\in E\cup U),\qquad c_i=1/k_*\quad(i\in A),\\
 &w\cdot q^w-P^w\ge0,\qquad
 w\cdot q^w-P^w\ge w\cdot q^{w'}-P^{w'}\quad(w'\in\mathcal W).
\end{aligned}
\end{equation}
The sum includes the auxiliary item. Let \(F\) be the expected
payment counting zero on reports outside \(\mathcal W\). Thus
\begin{equation}\label{eq:payment}
 F=\sum_{w\in\mathcal W}\Pr(W=w)P^w .
\end{equation}
Write \(q=(q^w)_{w\in\mathcal W}\) and \(P=(P^w)_{w\in\mathcal W}\)
for the full lists of allocations and prices. The seller will
maximize a linear function of \(F\) and \(c\). The next lemma
controls the revenue and the delivery caps in both directions.

\begin{lemma}[Short reports]\label{lem:grid}
For any such \(X,\beta,\delta\), we can choose the partition,
levels and \(K\) from the marginals and the tolerances alone,
with \(|E|\) and \(K\) bounded in terms of \(J,\beta,\delta\)
alone. For every \(L>0\) the following hold.
\begin{enumerate}
\item\label{part:in}
For every finite menu \(M\) with prices at most \(L\), there is a
feasible solution to~\eqref{eq:constraints} with
\[
 c_i\le a_i(M)+\delta\quad(i\in[m]),\qquad
 F\ge\Rev_X(M)-2\beta L .
\]
\item\label{part:out}
Every feasible solution yields a menu on the original items with
prices at most \(L\), caps at most \(c\), and revenue at least
\(F-\beta L\) under \(X\). In addition to exit it uses at most
\(\max\{1,\binom{|A|}{k_*}\}\) options per report, each supported
on at most \(|E|+K+k_*\) items.
\end{enumerate}
\end{lemma}

\paragraph{Proof of Lemma~\ref{lem:grid}.}
We separate the incentive comparisons from the choice of levels.
For part~\ref{part:out}, Section~\ref{sec:expand} shows that the
buyer can realize the promised value of the auxiliary item whenever
the reserve contains enough items worth \(b_*\) and none worth more.
For part~\ref{part:in}, Section~\ref{sec:common} uses a common draw
to turn \(M\) into a menu for simulated values. The same menu
works whichever item exceeds the level in each group. Section~\ref{sec:complete}
then assigns options to all the
reports in \(\mathcal W\), including those the simulation misses.

Section~\ref{sec:sampling} supplies the two probability estimates
these arguments need. We choose the levels and the reserve before
seeing \(M\). Only the simulation may depend on \(M\).
Table~\ref{tab:notation} collects the notation through
Section~\ref{sec:combine}.

\begin{table}[!htb]
\centering
\small
\caption{Notation for Sections~\ref{sec:main} to~\ref{sec:combine},
in order of appearance.}
\label{tab:notation}
\medskip
\renewcommand{\arraystretch}{1.06}
\begin{tabular}{@{}l@{\hspace{1.3em}}p{.665\linewidth}@{\hspace{1.3em}}l@{}}
\toprule
Symbol & Meaning & Section\\
\midrule
\(p_M(v),\ \Rev_V(M)\) & price type \(v\) pays in menu \(M\), expected
  revenue of \(M\) under \(V\) & \ref{sec:model}\\
\(a_i(M)\) & delivery cap, the largest chance of item \(i\) in any
  option of \(M\) & \ref{sec:model}\\
\addlinespace
\(X,\ \mathcal V,\ J\) & values on a finite grid, the grid, its number
  of points & \ref{sec:reports}\\
\(L,\ \beta,\ \delta\) & price ceiling, tolerance for event
  probabilities, tolerance for delivery caps & \ref{sec:reports}\\
\(E,\ U,\ A\) & items reported in full, items reported only above
  their levels, reserve items & \ref{sec:reports}\\
\(b_i,\ b_*,\ k_*\) & level of item \(i\), value of the auxiliary item,
  number of items in a reserve draw & \ref{sec:reports}\\
\(W=\Phi(X),\ S(w),\ K\) & report, items of \(U\) above their levels in
  report \(w\), bound on their number & \ref{sec:reports}\\
\(q^w,\ P^w\) & allocation and price for report \(w\) &
  \ref{sec:program}\\
\(c_i,\ F\) & upper bound on the delivery cap of item \(i\), expected
  payment on the reports we keep & \ref{sec:program}\\
\addlinespace
\(g,\ b_g,\ I_g\) & group of items, their common level, the chosen item
  & \ref{sec:common}\\
\(d=(B,I),\ Z\) & common draw of initial values and chosen items,
  signal & \ref{sec:common}\\
\(Y_d(z)\) & simulated values for common draw \(d\) and signal \(z\) &
  \ref{sec:common}\\
\(N_d,\ G_d(z,s)\) & menu built from \(d\), largest gross value from
  reporting \(s\) when the signal is \(z\) & \ref{sec:common}\\
\addlinespace
\(\theta_i,\ \chi_i\) & chance that \(X_i\) exceeds the current level,
  chance that it equals the level & \ref{sec:levels}\\
\(\Lambda\) & bound on the expected number of unassigned items above
  the level & \ref{sec:levels}\\
\(\kappa,\ \gamma\) & largest ratio \(\theta_i/\chi_i\) allowed for
  assignment, expected number of items needed at a level &
  \ref{sec:levels}\\
\(\eta,\ h,\ \xi\) & error per change of law, bound on the sum of
  \(\theta_i\) in a group, spread of conditional laws in a group &
  \ref{sec:levels}\\
\addlinespace
\(\sigma,\ \widetilde V,\ r\) & unit of revenue, values and optimal
  revenue in that unit & \ref{sec:scale}\\
\(D_1,\ D_2\) & largest and second-largest coordinates of
  \(\widetilde V\) & \ref{sec:scale}\\
\(R_i(T),\ H_T(a)\) & best revenue from item \(i\) alone at prices at
  least \(T\), credit for the probability left to sell &
  \ref{sec:scale}, \ref{sec:remaining}\\
\((L,T],\ t\) & price interval, error allowance per step &
  \ref{sec:interval}\\
\(\pi_T,\ X^\circ\) & chance that all values lie below \(T\), values
  conditional on that event & \ref{sec:interval}\\
\(\rho,\ Q\) & grid spacing, largest optimum of the linear programs &
  \ref{sec:objective}\\
\bottomrule
\end{tabular}
\end{table}

\section{Why a False Report Does Not Help}\label{sec:incentives}

Raising a low value to its assigned level in~\eqref{eq:report}
has two effects. It makes a deviation look more valuable, which
helps when we implement the solution. It can also make the option
intended for the buyer look more valuable. The support restriction
in~\eqref{eq:constraints} rules out the second effect. We begin
the proof of Lemma~\ref{lem:grid} with the implementation.

\subsection{Offering the reserve draw}\label{sec:expand}

Suppose that the reserve succeeds with probability at least \(1-\beta\).
Success means that
\begin{equation}\label{eq:reserve}
 X_i\le b_*\quad(i\in A),\qquad
 |\{i\in A:X_i=b_*\}|\ge k_* .
\end{equation}
To implement a feasible solution, we keep the original item
probabilities and the price of each option. For a reserve draw,
we divide \(q_*^w\) equally among any \(k_*\) items in \(A\)
and list every such choice. Each reserve item receives at most
\(1/k_*\). We include exit.

Suppose the reserve succeeds and \(w=\Phi(X)\in\mathcal W\). The buyer can attain \(w\cdot q^w\)
by choosing \(k_*\) items worth \(b_*\) for the reserve draw
whenever \(q_*^w>0\). Every other item offered by that report has its true value.
For any deviation to \(w'\), the buyer gets at most \(w\cdot q^{w'}\)
in gross value, since the reserve items are worth at most \(b_*\)
and \(X_i\le w_i\) outside the reserve. By~\eqref{eq:constraints}
and the tie rule, the payment is at least \(P^w\).
Unlisted reports contribute nothing to \(F\), and reserve failure
costs at most \(\beta L\) in expectation. The expansion thus
earns at least \(F-\beta L\), as required in
Lemma~\ref{lem:grid}, part~\ref{part:out}.

\subsection{One common draw for all reports}\label{sec:common}

For the other direction fix a finite menu \(M\) with prices at
most \(L\). Write \(a_i=a_i(M)\) for its delivery caps. We will
simulate a value vector \(Y\) with nearly the same law as \(X\).
Two independent random choices determine \(Y\). The first selects
which item in each group can exceed its level. The second
determines the value of that item.

Partition a subset of \(U\) into at most \(K\) groups. For each
group \(g\), all \(i\in g\) have a common level \(b_g=b_i\) and their
caps \(a_i\) differ by at most \(\delta\). The groups may depend on
\(M\). Draw an initial value \(B_i\) for each \(i\in U\cup A\) and choose one
item \(I_g\in g\) per group, writing \(I=(I_g)_g\). We require
\begin{equation}\label{eq:hit}
 0\le B_i\le b_i\ (i\in U),\qquad B_{I_g}=b_g,\qquad
 0\le B_i\le b_*\ (i\in A).
\end{equation}
The \emph{common draw} consists of the vector \(B=(B_i)_{i\in U\cup A}\)
and the choices \(I\). Independently of \((B,I)\), draw a signal
\(Z\) with one coordinate \(Z_i\) for each \(i\in E\) and one
coordinate \(Z_g\ge b_g\) per group. All values lie on the grid.

For a fixed common draw \(d=(B,I)\) and a realization \(z\) of
\(Z\), write \(Y_d(z)\) for the simulated vector. Item \(i\in E\)
takes value \(z_i\), and the chosen item \(I_g\) in each group
takes value \(z_g\). Every other item keeps
its initial value \(B_i\). We need the resulting random vector
\(Y\) to satisfy
\begin{equation}\label{eq:simulation}
 Y=Y_{(B,I)}(Z),\qquad \TV(X,Y)\le\beta .
\end{equation}
Here \(\TV\) denotes total variation distance, the largest absolute
difference between the probabilities of the same event under the
two laws. Section~\ref{sec:sampling} constructs both draws.

\paragraph{Moving probability.}
Fix \(d\) for all signals, as in Figure~\ref{fig:draw}. Write
\(z\) for the true signal and \(s\) for a possible signal the buyer
might report. At values \(Y_d(s)\) the buyer chooses an option
\((x^s,p_d^s)\) from \(M\). We suppress \(d\) in \(x^s\)
and the probabilities derived from it. We build a menu \(N_d\) with exit and the following
options at price \(p_d^s\) for each \(s\).

Keep the probabilities on \(E\). Let \(I^+(s)=\{I_g:s_g>b_g\}\)
be the chosen items whose reported values exceed their levels.
For each \(I_g\in I^+(s)\) the buyer may assign its probability
to any one member of \(g\). We include every combination of these
choices. We give the buyer a chance \(\alpha_s\) of the auxiliary
item in place of the remaining probabilities. To preserve their
gross value we set
\[
 b_*\alpha_s=\sum_{i\notin E\cup I^+(s)} B_i x_i^s .
\]
By~\eqref{eq:hit} each replaced item is worth at most \(b_*\)
at its initial value, so the replacement fits within the original
total probability.

\paragraph{Claiming or concealing a high value.}
Consider a buyer on \(E\cup U\cup\{*\}\) with values \(z_i\)
on \(E\), maximum value \(z_g\) in each group \(g\), and auxiliary
value \(b_*\). Let \(G_d(z,s)\) be the largest gross value this
buyer can obtain in \(N_d\) by reporting \(s\). Then
\[
 G_d(z,s)=\sum_{i\in E} z_i x_i^s+
        \sum_{g:s_g>b_g} z_g x^s_{I_g}+b_*\alpha_s .
\]
Only groups in which the report hides a value above the level can change the
value of the original option. In fact,
\begin{equation}\label{eq:deviation}
 Y_d(z)\cdot x^s-G_d(z,s)
    =\sum_{g:s_g=b_g}(z_g-b_g)x^s_{I_g}\ge0 .
\end{equation}
If \(s_g>b_g\) but \(z_g=b_g\), the best item the buyer can name
is worth exactly \(B_{I_g}=b_g\). This is where equality in
\eqref{eq:hit} matters. If \(s_g=b_g<z_g\), the lost value
appears on the right of~\eqref{eq:deviation}. At \(s=z\) the
loss vanishes. Since the buyer chooses \((x^z,p_d^z)\) at \(Y_d(z)\),
\[
 G_d(z,z)-p_d^z=Y_d(z)\cdot x^z-p_d^z
       \ge Y_d(z)\cdot x^s-p_d^s\ge G_d(z,s)-p_d^s .
\]
The left side is nonnegative. Thus the buyer pays at least \(p_d^z\),
even if the item attaining a group maximum differs from \(I_g\).

\Needspace{17\baselineskip}
\paragraph{Fixing the common draw.}
We must fix \(N_d\) before seeing the buyer's values. Recall that
\(p_d^z=p_M(Y_d(z))\) is the original payment for signal \(z\).
To evaluate this fixed menu, take any possible common draw \(d'\),
including \(d\) itself.
For the same signal \(z\), the type \(w'=\Phi(Y_{d'}(z))\)
satisfies
\[
 w'_i=z_i\quad(i\in E),\qquad
 \max_{i\in g}w'_i=z_g\quad\text{for every group }g,\qquad
 w'_* = b_* .
\]
Indeed, the item chosen by \(d'\) has value \(z_g\) and
every other item in the group is at its level after applying
\(\Phi\). The buyer can name the item chosen by \(d'\) in \(N_d\),
even if \(d\) chose a different item. Thus every report \(s\) still offers
exactly the best gross value \(G_d(z,s)\) computed with \(d\).
The incentive comparison gives the pointwise bound
\begin{equation}\label{eq:two-draws}
 p_{N_d}\bigl(\Phi(Y_{d'}(z))\bigr)\ge p_d^z
 \qquad\text{for every }d,d',z .
\end{equation}

Because the signal is independent of the common draw, the average of
\(\E_Z[p_d^Z]\) over \(d\) equals \(\Rev_Y(M)\). We choose one
\(d\) attaining at least this average and set \(N=N_d\).
Averaging~\eqref{eq:two-draws} over a fresh \(d'\) and \(Z\)
now gives
\[
 \Rev_{\Phi(Y)}(N)\ge \E_Z[p_d^Z]\ge\Rev_Y(M).
\]
Every \(i\in E\cup U\) has cap at most \(a_i+\delta\) in \(N\).
Indeed, a probability moved within a group comes from one item
whose cap differs from the recipient's by at most \(\delta\).

\subsection{Covering all the reports}\label{sec:complete}

A report in \(\mathcal W\) may list several values above the level
in one group or none in any group. For each \(w\in\mathcal W\) take its chosen
option in \(N\). If \(i\in U\setminus S(w)\) receives probability
\(q_i\), remove that probability and give the buyer the same
gross value \(q_i b_i\) through the auxiliary item. Since
\(b_i\le b_*\), the total probability does not increase.
This preserves value for \(w\). Every other report values
\(i\) at least at \(b_i\), so no deviation to this
option gains value. Making the changes for all reports gives
\eqref{eq:constraints} with \(c_i=\min\{1,a_i+\delta\}\) off the
reserve and \(c_i=1/k_*\le\delta\) on it.

For any vector \(w\) of the form~\eqref{eq:report}, count the
payment \(p_N(w)\ind_{\{|S(w)|\le K\}}\), where \(\ind\) denotes
the event indicator. Under \(W\) its expectation is \(F\).
We also evaluate it at vectors of zero probability under \(W\).
Under \(\Phi(Y)\) the indicator is always one, since at most one
item per group and no ungrouped item of \(U\) can exceed its level.
Both this payment and the payment in \(M\) lie in \([0,L]\).
Applying~\eqref{eq:simulation} to each in turn gives
\begin{equation}\label{eq:grid-in}
 F\ge \Rev_{\Phi(Y)}(N)-\beta L
   \ge \Rev_Y(M)-\beta L
   \ge \Rev_X(M)-2\beta L .
\end{equation}

\section{Choosing the Levels and Drawing the Values}\label{sec:sampling}

We now construct the reserve in~\eqref{eq:reserve} and the common
draw in~\eqref{eq:hit}--\eqref{eq:simulation}. Both rely on
items that are much more likely to equal a level than to exceed it.
An item that fails this test at ten dollars may pass it at a
hundred dollars. This is why we start at the top.

\subsection{Assigning levels before seeing the menu}\label{sec:levels}

We work down the grid, including zero. For each unassigned item
\(i\) we distinguish exceeding the current level \(b\) from meeting it exactly. Write
\[
 \theta_i=\Pr(X_i>b),\qquad \chi_i=\Pr(X_i=b).
\]
These probabilities and the bounds below refer to the current
level. Write \(\Lambda\) for an upper bound on the expected number
\(\sum_i\theta_i\) of unassigned items above it. We start with
\(\Lambda=1\). Let \(\kappa\) be the largest ratio of the two
probabilities we allow for assignment. We specify it
in~\eqref{eq:constants}. An item qualifies if
\(\chi_i>0\) and \(\theta_i\le\kappa\chi_i\).
We assign all qualifying items to \(b\) if the expected number of
them worth exactly \(b\) reaches the threshold
\[
 \gamma=\ceil{\max\{2k_*,8/\beta\}} .
\]
Otherwise we assign none. An assigned item leaves the procedure.

For the items left over, the sum of the \(\chi_i\) is less
than \(\gamma\) among those that qualify and at most
\(\Lambda/\kappa\) among the rest. To reach \(b\) is to exceed
the next lower grid point, if there is one. An upper bound on
the expected number left that reach \(b\) is therefore
\begin{equation}\label{eq:recursion}
 \Lambda_{\rm next}=\Lambda+\Lambda/\kappa+\gamma .
\end{equation}
After the step at zero the same bound counts the remaining items,
since every value reaches zero. These items form \(E\).

Within a group we want at most one value above \(b\) with
high probability. We also want all reserve values at or below
their level, and setting the chosen item's initial value to
\(b\) should change the distribution very little.
We allow total variation error \(\eta\) per change of law at each
level (Table~\ref{tab:errors}). Within a group, \(h\) bounds the
sum of the \(\theta_i\), and \(\xi\) bounds how much the probability
of any grid value can vary across items conditional on exceeding \(b\).
We use
\[
 \eta=\frac{\beta}{5J},\qquad h=\frac{\eta}{\Lambda},\qquad
 \xi=\frac{\eta}{J\Lambda}.
\]
We sort items into at most \(n_{\rm bin}(b)\)
bins and split the bins into at most \(K_b\) groups. We retain a
group if the sum of its \(\theta_i\) is at least \(h_{\min}\)
and discard it otherwise. Only retained groups can have values
above \(b\) in the simulation. Set
\begin{equation}\label{eq:constants}
\begin{aligned}
 n_{\rm bin}(b)&=\ceil{1/\delta}\ceil{1/\xi}^{J},&
 K_b&=n_{\rm bin}(b)+\ceil{2\Lambda/h},\\
 h_{\min}&=\eta/K_b,&
 \kappa&=\min\{h/2,\ \eta/(\gamma+1),\ h_{\min}(\eta/K_b)^2\}.
\end{aligned}
\end{equation}
We take \(K=\sum_{b\in\mathcal V}K_b\). Since~\eqref{eq:recursion}
runs for \(J\) steps, the bounds on \(|E|\) and \(K\) depend
only on \(J,\beta,\delta\).

\begin{table}[!htb]
\centering
\small
\caption{How the parameters at level \(b\) control the error.
Here \(\Lambda\) bounds the expected number of values above \(b\)
among unassigned items, and \(\eta=\beta/(5J)\).}\label{tab:errors}
\medskip
\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Choice & Event or change in law & Bound \\
\midrule
\(\gamma\) & Too few reserve items worth \(b\) & \(4/\gamma\le\beta/2\)\\
\(\kappa\le\eta/(\gamma+1)\) & A reserve value above \(b\) & \(\kappa(\gamma+1)\le\eta\)\\
\(h_{\min}\) & A value above \(b\) in a discarded group & \(K_b h_{\min}=\eta\)\\
\(h,\ \kappa\le h/2\) & Allowing at most one high value per group & \(h\Lambda=\eta\)\\
\(\xi\) & Averaging conditional laws within groups & \(J\xi\Lambda/2=\eta/2\)\\
\(\kappa\le h_{\min}(\eta/K_b)^2\) & Setting \(B_{I_g}=b\) in each retained group &
\(\tfrac12 K_b\sqrt{\kappa/h_{\min}}\le\eta/2\)\\
\bottomrule
\end{tabular*}
\end{table}

\paragraph{The reserve.}
Let \(b_*\) be the highest positive level assigned, or zero if
there is none. For \(b_*>0\), we take items assigned to \(b_*\)
in index order until the sum of their \(\chi_i\) first reaches
\(\gamma\). The assignment rule guarantees that this set \(A\)
exists. Write \(\mu_A=\sum_{i\in A}\chi_i\) for the expected
number of reserve items worth \(b_*\). Then
\(\gamma\le\mu_A\le\gamma+1\), so \(|A|\ge k_*\).
Independence bounds the variance by \(\mu_A\). Since
\(\mu_A\ge2k_*\), \technique{Chebyshev's inequality} bounds the
probability of fewer than \(k_*\) such items by \(4/\mu_A\). A \technique{union
bound} on values above \(b_*\) gives a total failure probability
in~\eqref{eq:reserve} of at most
\[
 4/\gamma+\kappa(\gamma+1)\le\beta .
\]
Here \(\kappa\) is the value at \(b_*\). All assigned items outside
the reserve form \(U\). The seller now has all the data needed
for~\eqref{eq:constraints}.

\subsection{Which item exceeds the level and by how much?}\label{sec:group}

Now fix \(a_i=a_i(M)\) for the menu \(M\) from
Section~\ref{sec:common}. We construct the groups at each level \(b\)
using its parameters
from~\eqref{eq:constants}. For \(i\in U\) assigned to \(b\) with
\(\theta_i>0\), let \(\nu_i\) be the law of \(X_i\) conditional on
\(X_i>b\), a probability vector on the grid.

\paragraph{Forming groups.}
Partition \([0,1]\) into \(\ceil{1/\delta}\) equal intervals for
the cap and \(\ceil{1/\xi}\) equal intervals for each coordinate
of \(\nu_i\), including 1 in the last interval. The interval
indices put the items in at most \(n_{\rm bin}(b)\) bins. For
a group \(g\), let \(\theta(g)=\sum_{i\in g}\theta_i\) be the
expected number of its values above \(b\). In each bin, take items
in index order and close a group when \(\theta(g)\) reaches \(h/2\). As
\(\theta_i\le\kappa\le h/2\), each group has \(\theta(g)\le h\).
At most \(2\Lambda/h\) groups reach \(h/2\), and each bin leaves
at most one smaller group. This gives the bound \(K_b\).

We keep only groups with \(\theta(g)\ge h_{\min}\). On all discarded groups
we draw independent low values, meaning \(X_i\) conditional on
\(X_i\le b\). The probability that any discarded item exceeds \(b\)
is at most \(K_b h_{\min}=\eta\), which bounds the total variation cost.
Items with \(\theta_i=0\) already have the low law. We sample the
initial values of the reserve items from their low laws. This
costs at most \(\kappa(\gamma+1)\le\eta\) once, at the reserve level.

\paragraph{Allowing one value above the level.}
In each retained group we allow one value above \(b\) with
probability \(\theta(g)\) and none otherwise. In the first case
we choose item \(i\) with probability \(\omega_i=\theta_i/\theta(g)\)
and draw its value from \(\nu_i\). All remaining items have
independent low values. The new law adds mass only to outcomes
with exactly one value above \(b\). For item \(i\)
the added mass is
\[
 \theta_i\left(1-\prod_{j\in g\setminus\{i\}}(1-\theta_j)\right)\le \theta_i \theta(g) ,
\]
since the original values were independent. Thus the total variation
cost is at most \(\theta(g)^2\) per group and \(h\Lambda=\eta\) at this
level.

Let \(\bar\nu_g=\sum_{i\in g}\omega_i\nu_i\) be the average of
the conditional laws with the selection probabilities as weights.
We use \(\bar\nu_g\) for every selected item to make the high value
independent of which item we choose.
Each coordinate changes by at most \(\xi\), by the binning rule.
Weighting each group by \(\theta(g)\), the cost at this level
is at most \(J\xi\Lambda/2\).

\subsection{Choosing an item even when none exceeds the level}\label{sec:forcing}

We need the chosen item to have value exactly \(b\) when the
buyer falsely reports a value above \(b\). Choosing an item only after
observing the low values could leave us with no item worth \(b\).

In each retained group draw \(I_g\) with probabilities \(\omega_i\),
set \(B_{I_g}=b\), and draw the other initial values independently
from their low laws. Independently, set \(Z_g=b\) with probability
\(1-\theta(g)\) and otherwise draw \(Z_g\) from \(\bar\nu_g\).
When \(Z_g>b\), it replaces the initial value, so the law is
exactly the one in Section~\ref{sec:group}. We need only bound
the change when \(Z_g=b\).

Let \(\tau_g\) be the product of the low laws in \(g\). Under this law
the probability that item \(i\) is exactly at its level is
\(\chi_i^{\rm low}=\Pr(X_i=b\mid X_i\le b)=\chi_i/(1-\theta_i)>0\).
Given \(I_g=i\), the initial values in \(g\) have law
\(\tau_g\) conditioned on \(B_i=b\). Averaging over \(I_g\) gives
their density \(\psi_g\) relative to \(\tau_g\),
\begin{equation}\label{eq:density}
 \psi_g(B)=\sum_{i\in g}\frac{\omega_i}{\chi_i^{\rm low}}\ind_{\{B_i=b\}} .
\end{equation}
Equivalently, we can first draw the initial values with
density~\eqref{eq:density} and then choose among the items with
\(B_i=b\) using weights \(\omega_i/\chi_i^{\rm low}\). The density vanishes
when no such item exists.

Under \(\tau_g\) the density has mean one. Independence gives
\begin{equation}\label{eq:variance}
 \Var_{\tau_g}(\psi_g)=\sum_{i\in g}\omega_i^2(1/\chi_i^{\rm low}-1)
 \le \max_{i\in g}\frac{\omega_i}{\chi_i^{\rm low}}
 \le \frac{\kappa}{\theta(g)}\le(\eta/K_b)^2 .
\end{equation}
The last two bounds use the assignment test \(\theta_i\le\kappa \chi_i\)
and the retention threshold \(\theta(g)\ge h_{\min}\).
By \technique{Cauchy--Schwarz} the total variation cost
\(\tfrac12\E_{\tau_g}|\psi_g-1|\) is at most \(\eta/(2K_b)\) per group.

We draw the groups independently and include the original values
on \(E\) in the independent signal. The reserve already satisfies
\eqref{eq:reserve}. For~\eqref{eq:simulation}, coupling the groups
separately adds at most \(4\eta\) per level and \(\eta\) for the reserve.
Thus the comparison in~\eqref{eq:grid-in} applies because
\begin{equation*}
 \TV(X,Y)\le(4J+1)\eta\le\beta .\tag*{\qedsymbol}
\end{equation*}

\section{Revenue from Large Values}\label{sec:tail}

Suppose the largest chance of receiving book \(i\) among low-price
options is \(a_i\). At most \(1-a_i\) remains to sell to a buyer
who values only that book. We quantify the effect of the other items.
Under unit demand their entire contribution to any lottery is
bounded by the largest of their values.

\subsection{A scale and two tail estimates}\label{sec:scale}

We first choose a unit of revenue and then bound the chance that
one or two values are large in that unit. Let
\[
 s_0=\sup_{y\ge0}y\Pr\!\left(\max_i V_i\ge y\right)
\]
be the best revenue from a common price. It is positive since
\(R>0\), and at most \(R\) since the seller can offer every item
at that price. We measure values and payments in units of
\(\sigma\ge s_0\), taking \(\sigma=s_0\) throughout the main text.
The normalized values are \(\widetilde V=V/\sigma\) and the
normalized optimal revenue is \(r=R/\sigma\). Let \(D_1,D_2\) be
the largest and second-largest coordinates of \(\widetilde V\),
counting ties and taking \(D_2=0\) for one item.

For \(y\ge2\), common pricing and independence give
\begin{equation}\label{eq:common}
 \Pr(D_1\ge y)\le1/y,\qquad
 \sum_i\Pr(\widetilde V_i\ge y)\le-\log\Pr(D_1<y)\le 2/y .
\end{equation}
A threshold \(T\ge2\) defines the tail event \(D_1\ge T\).
For \(2\le y\le T\), the event
\(\{D_1\ge T,D_2\ge y\}\) requires distinct items reaching \(T\)
and \(y\), so its probability is at most \(4/(Ty)\) by independence
and~\eqref{eq:common}. Above \(T\) we count unordered pairs
reaching \(y\), giving \(2/y^2\). Using \(1/T\) below 2, the
\technique{tail integral formula} gives
\begin{equation}\label{eq:second}
 \E[D_2\ind_{\{D_1\ge T\}}]\le (4+4\log T)/T .
\end{equation}

Let \(R_i(T)\) be the supremum of the revenue from offering
item \(i\) alone at a price at least \(T\), in normalized units.
Write \(R_\Sigma(T)\) for the sum of these revenues. Thus
\[
 R_i(T)=\sup_{y\ge T}y\Pr(\widetilde V_i\ge y),\qquad
 R_\Sigma(T)=\sum_i R_i(T).
\]
For each item choose prices at least \(T\) whose revenues
approach \(R_i(T)\). Offer all items at these prices. Whenever item \(i\) reaches its price and all
other values are below \(T\), the buyer takes \(i\), including
at equality by the tie rule. These events are disjoint.
Independence and~\eqref{eq:common} give, on taking limits,
\begin{equation}\label{eq:weights}
 R_\Sigma(T)\le r/(1-1/T)\le 2r .
\end{equation}

\subsection{The value of the remaining probability}\label{sec:remaining}

We use the \technique{modified revenue objective} of Kothari et al.\
\cite[Definitions~6.4 and~6.5]{kms19}. For a vector
\(a=(a_i)_{i\in[m]}\) of delivery caps or upper bounds on them,
let \(H_T(a)\) be the credit for the remaining probability,
valued at the weights \(R_i(T)\),
\begingroup\boldmath
\[
 H_T(a)=\sum_i(1-a_i)R_i(T).
\]
\endgroup
The next bound uses the second-highest value and allows even the
mean of a single item to be infinite.

\begin{lemma}[Tail payments]\label{lem:tail}
Let \(L\ge1\) and \(T\ge2\). For a finite menu \(M\), let
\(M_{\le L}\) consist of its options priced at most \(L\).
With \(a_i=a_i(M_{\le L})\),
\begin{equation}\label{eq:tail}
 \E[p_M(\widetilde V)\ind_{\{D_1\ge T\}}]
 \le H_T(a)+(L+4+4\log T)/T .
\end{equation}
\end{lemma}

\begin{proof}
We give the \technique{envelope argument} of
\cite[\textbf{Lemma~7}]{lsx26} here, accounting for the other
items under unit demand. The idea is to price each increase
in the chance of receiving item \(i\) above \(a_i\) at the
value where it first becomes optimal. Increases already in
place at \(T\) are priced at that threshold.

\proofstep{Pricing the increases}
Fix the other item values \(v_{-i}=(v_j)_{j\ne i}\). Write
\(u(y)\) for the buyer's maximum utility in \(M\) when item
\(i\) is worth \(y\). An option attaining \(a_i\)
costs at most \(L\). Since all other values are nonnegative,
\(u(y)\ge a_i y-L\). As a maximum of finitely many affine functions,
\(u\) has a nondecreasing right derivative in \([0,1]\). At a tie
this derivative is the largest delivery probability for \(i\)
among the maximizers, so it bounds the probability actually chosen.

Write \(f(y)=\max\{0,u'_+(y)-a_i\}\) for the excess of this
derivative over the cap, truncated at zero. If \(f\) vanishes on
\([T,y]\), the low-price option gives the bound below. Otherwise let \(y_0\)
be the first point in \([T,y]\) with \(f(y_0)>0\), which exists
because \(f\) is a right-continuous step function with finitely
many jumps. Starting from \(u(y_0)\ge a_i y_0-L\), integrate
\(u'_+=a_i+f\) from \(y_0\) to \(y\). In either case,
\begingroup\boldmath
\[
 u(y)\ge a_i y-L+\int_T^y f(z)\,dz\qquad(y\ge T).
\]
\endgroup
Put mass \(f(T)\) at \(T\) and the size of each subsequent jump
of \(f\) at its location. The resulting measure \(\mu_i\) depends
only on \(v_{-i}\) and \(M\), and has mass at most \(1-a_i\).
Each unit of mass at \(z\le y\) contributes \(y-z\) to the
integral and \(y\) to \(yf(y)\). Thus
\[
 yf(y)-\int_T^y f(z)\,dz=\int_{[T,y]}z\,d\mu_i(z).
\]
This includes a jump at \(y\), even if the buyer chooses the
smaller delivery probability there.

\proofstep{Charging the other items}
The chosen option gives \(i\) with probability at most \(a_i+f(y)\).
All other items together have probability at most one, so their
gross value is at most \(\max_{j\ne i}v_j\), with the empty maximum
zero. Subtracting the utility bound from gross value gives
\[
 p_M(y,v_{-i})\le L+\max_{j\ne i}v_j+
                   \int_{[T,y]}z\,d\mu_i(z) .
\]
On \(D_1\ge T\) we apply this to a largest item, breaking ties
by index. The first two terms contribute at most the error
in~\eqref{eq:tail} by~\eqref{eq:common} and~\eqref{eq:second}.

Conditioning on being largest can change the law of \(\widetilde V_i\).
We can sum the nonnegative integral over all \(i\) with \(\widetilde V_i\ge T\).
Given \(\widetilde V_{-i}\), independence and \technique{Tonelli's theorem} bound its
expected contribution for item \(i\) by
\[
 \int_{[T,\infty)}z\Pr(\widetilde V_i\ge z)\,d\mu_i(z)
 \le (1-a_i)R_i(T).\qedhere
\]
\end{proof}

\section{Combining Lotteries and Single-Item Offers}\label{sec:combine}

We use a short menu for values below \(T\) and single-item offers
for larger values. The seller faces a tradeoff. Raising an item's
delivery cap can improve the lotteries but reduces the price the
seller can charge for certainty. The linear program will choose
upper bounds on the caps along with the lotteries.

\subsection{Leaving a gap in prices}\label{sec:interval}

We first find a wide price interval from which a near-optimal menu
earns little. We can then drop these prices at a small cost and
keep the low prices far below the values we call high.

We take \(\sigma=s_0\), so \(r\ge1\), and use \(t=\varepsilon/24\)
as our error allowance per step. In each interval \((L,T]\),
\(L\) is the ceiling for low prices and \(T\) is the threshold
for a high value. We form \(\ceil{1/t}\) such intervals starting
at \(L=1\), with \(T=1024L/t^3\) and each new \(L\) equal to the
preceding \(T\). The ratio between the endpoints ensures the three bounds
below. For the first we use \(\log T\le\sqrt T\).
\begin{equation}\label{eq:separation}
 \frac{L+4+4\log T}{T}\le t,\qquad
 (1-t)tT>L,\qquad
 \frac{2}{t^2T}\le t .
\end{equation}
For each interval let \(\pi_T=\Pr(D_1<T)\) be the probability
that all values fall below the threshold. Let \(X^\circ\) have
the law of \(\widetilde V\) conditional on this event, which has
positive probability by~\eqref{eq:common}. It restricts each
coordinate separately, preserving independence.

By~\eqref{eq:finite} we can choose a finite menu \(M\) earning
at least \((1-t)r\). Since the intervals are disjoint, for one
of them the expected payment from prices in \((L,T]\) is at most
\(tr\). Let \(M_0=M_{\le L}\) consist of the options priced
at most \(L\), with caps \(a_i=a_i(M_0)\). On \(D_1<T\), individual rationality rules out
payments above \(T\), and any buyer originally paying at most \(L\)
can still buy the same option. Subtracting the payments in the
omitted interval and applying Lemma~\ref{lem:tail} on \(D_1\ge T\) gives
\begin{equation}\label{eq:interval}
 \pi_T\Rev_{X^\circ}(M_0)+H_T(a)\ge(1-2t)r-t .
\end{equation}

\subsection{Choosing upper bounds on delivery probabilities}\label{sec:objective}

For each interval we write a linear program that chooses the
low-price menu and the upper bounds on the caps together. We then
show that the largest optimum of these programs is at least
\((1-9t)r\).

In each program we use grid spacing \(\rho=t^2/2\) and round \(X^\circ\)
down coordinatewise to obtain the grid vector \(X\) of
Section~\ref{sec:reports}. Its grid \(\mathcal V\) consists of all
nonnegative multiples of \(\rho\) below \(T\). Since delivery
probabilities sum to at most one, every option changes in gross
value by at most \(\rho\), independently of \(m\).

We use the \technique{price discount argument} in the proof of
\cite[\textbf{Proposition~7.5}]{kms19}. To move a menu from
\(X^\circ\) to \(X\) or back, multiply its prices by \(1-t\).
For a value vector and its rounded version,
let \(p\) be the original choice's price and \(p'\) the price,
before discounting, of the new choice. Adding the two optimality
inequalities cancels the common utility terms and gives
\begin{equation}\label{eq:discount}
 t(p-p')\le2\rho,\qquad (1-t)p'\ge(1-t)p-t .
\end{equation}
The caps are unchanged.

Apply Lemma~\ref{lem:grid} to the grid with
\(\delta=t\) and \(\beta=t/L\). The objective adds the expected
payment \(\pi_T F\) from the retained reports below \(T\) to the
credit \(H_T(c)\) for the tail. For each interval we solve
\begin{equation}\label{eq:objective}
 \max\big\{\pi_T F+H_T(c): (q,P,c)
           \text{ satisfies }\eqref{eq:constraints}\big\}.
\end{equation}
The zero allocation with zero prices and the prescribed upper
bounds for the reserve is feasible. The feasible set is compact, so an optimum
exists. Let \(Q\) be the largest optimum across the intervals.

To bound \(Q\), use the interval from~\eqref{eq:interval}.
Transfer \(M_0\) to the grid by~\eqref{eq:discount}, then apply
part~\ref{part:in} of Lemma~\ref{lem:grid}. The caps can increase
by at most \(t\), costing at most \(tR_\Sigma(T)\) in the tail.
Using~\eqref{eq:weights} and \(r\ge1\) gives
\begin{equation}\label{eq:lower}
 Q\ge (1-t)\big((1-2t)r-t\big)-t-2\beta L-tR_\Sigma(T)
 \ge (1-9t)r .
\end{equation}

We now use the interval attaining \(Q\), which may be different.
Expand its solution by part~\ref{part:out} of Lemma~\ref{lem:grid}
and discount by~\eqref{eq:discount} to return to \(X^\circ\).
The resulting menu \(N_0\) has caps at most \(c\), prices at most
\(L\), and
\begin{equation}\label{eq:low}
 \pi_T\Rev_{X^\circ}(N_0)+H_T(c)
 \ge(1-t)Q-\beta L-t\ge(1-12t)r .
\end{equation}

\subsection{Selling the remaining probability}\label{sec:sell}

For each item with \(1-c_i\ge t\) and \(R_i(T)>0\), choose a
price \(y_i\ge T\) for selling the item alone that earns
\(y_i\Pr(\widetilde V_i\ge y_i)\ge(1-t)R_i(T)\). This is possible even
when the supremum is not attained. We add a deterministic offer
of item \(i\) at price
\begin{equation}\label{eq:price}
 (1-t)(1-c_i)y_i .
\end{equation}
By~\eqref{eq:separation} every added price exceeds \(L\).
Thus adding these offers cannot reduce any payment from \(N_0\).

For each added offer consider the event
\begin{equation}\label{eq:sale}
 \widetilde V_i\ge y_i,\qquad \max_{j\ne i}\widetilde V_j\le t^2T/2 .
\end{equation}
These events are disjoint and lie in \(\{D_1\ge T\}\).
Every option in \(N_0\) gives utility at most
\(c_i \widetilde V_i+t^2T/2\). The new offer of \(i\) beats this by at least
\[
 (1-c_i)\widetilde V_i-(1-t)(1-c_i)y_i-t^2T/2\ge t^2T/2>0 .
\]
It also beats exit and every other new offer, since its utility
is at least \(t y_i\) and the other items are worth at most
\(t^2T/2\). By~\eqref{eq:common} and~\eqref{eq:separation}, the chance that
any other value exceeds \(t^2T/2\) is at most \(t\). Independence
gives probability at least \((1-t)\Pr(\widetilde V_i\ge y_i)\) for~\eqref{eq:sale}.

Omitting the items with \(1-c_i<t\) costs at most \(tR_\Sigma(T)\).
The discount, the choice of \(y_i\), and the restriction on the
other values each cost a factor \(1-t\). By~\eqref{eq:weights}
the revenue on the tail is at least
\begin{equation}\label{eq:realize}
 (1-t)^3\big(H_T(c)-tR_\Sigma(T)\big)\ge H_T(c)-8tr .
\end{equation}

\subsection{Counting all options}\label{sec:count}

\begin{proof}[Proof of Theorem~\ref{thm:menu}]
Use the expanded menu \(N_0\) and the offers in~\eqref{eq:price}.
By~\eqref{eq:low} on \(D_1<T\) and~\eqref{eq:realize} on its
complement, the menu earns at least \((1-20t)R\ge(1-\varepsilon)R\)
after we restore the original units.

There are at most \(J\le 1+\ceil{T/\rho}\) grid points. A report
lists the values on \(E\) and names at most \(K\) items in \(U\)
above their levels, with their values. This gives at most
\begin{equation}\label{eq:reports}
 n_0=J^{|E|}\sum_{j=0}^{\min\{m,K\}}\binom mj J^j
\end{equation}
reports. Each expands to at most \(m^{k_*}\) options. Including the
single-item offers and exit, the bounds on menu size and support
per option are respectively
\begin{equation}\label{eq:count}
 1+m+n_0m^{k_*},\qquad \max\{1,|E|+K+k_*\}.
\end{equation}
We can pad the list of items above their levels to length \(K\) with blanks.
Thus \(n_0\le J^{|E|}(1+mJ)^K\).
Let \(\Lambda_{\rm end}\) be the bound after the last step
of~\eqref{eq:recursion}, so \(|E|\le\Lambda_{\rm end}\).
Since \(m+1\ge2\), we may take \(C_\varepsilon\) to be the
maximum, over the intervals for \(t=\varepsilon/24\) and
\(t=\varepsilon/64\), of
\begin{equation}\label{eq:degree}
 1+(1+\ceil{\log_2 J})(\ceil{\Lambda_{\rm end}}+K+k_*).
\end{equation}
We include the second choice of \(t\) for Appendix~\ref{sec:queries}. All these quantities depend only on
\(\varepsilon\) and are computable for rational \(\varepsilon\).
\end{proof}

\paragraph{Dependence on the loss.}
For either choice of \(t\), the last interval has the largest
grid and right endpoint \((1024/t^3)^{\ceil{1/t}}\). We use
one bound \(\Delta\) for the grid size, the reciprocal tolerances
and the size of the reserve draw. Set
\[
 \Delta=\max_{t\in\{\varepsilon/24,\varepsilon/64\}}
     \ceil{(1024/t^3)^{\ceil{1/t}+1}} .
\]
Since \(\rho=t^2/2\), \(\beta=t/L\) and \(\delta=t\), we have
\(J,\beta^{-1},\delta^{-1},k_*\le\Delta\) in every interval.

To see how the grid affects the degree in \(m\), consider a level
with incoming bound \(\Lambda\). In~\eqref{eq:constants},
\(\eta^{-1}\le \Delta^3\) and \(\ceil{1/\xi}\le(\Delta\Lambda)^5\).
The \(J\) coordinates of a conditional distribution account for
the power \(J\) in \(n_{\rm bin}(b)\). The last term in the minimum defining
\(\kappa\) is \((\eta/K_b)^3\). Consequently
\[
 K_b\le(\Delta\Lambda)^{6\Delta},\qquad
 \kappa^{-1}\le(\Delta\Lambda)^{20\Delta},\qquad
 \Delta\Lambda_{\rm next}\le(\Delta\Lambda)^{32\Delta}.
\]
Starting at \(\Lambda=1\) and iterating at most \(\Delta\) times gives
\(\Delta\Lambda_{\rm end}\le \Delta^{(32\Delta)^\Delta}\). Each increment of
\(\Lambda\) is at least \(K_b\), so \(K\le\Lambda_{\rm end}\).
Substitution in~\eqref{eq:degree} gives
\begin{equation}\label{eq:degree-bound}
 C_\varepsilon\le \Delta^{(32\Delta)^{\Delta+1}} .
\end{equation}
Since \(\log \Delta=O(\varepsilon^{-1}\log(1/\varepsilon))\) as
\(\varepsilon\downarrow0\), this gives the triply exponential
bound following Theorem~\ref{thm:menu}.

\Needspace{25\baselineskip}
\section{Why the Degree Must Grow}\label{sec:lower}

In this section we call options priced at most 1 \emph{cheap}.
A seller who offers an equal chance of either of two books
for a dollar can still charge a high price for certainty.
Listing this offer for every pair takes quadratically many options.
We bound the revenue of a seller who lists fewer options, even if
each lottery can involve the whole catalogue.

\begin{theorem}[Lower bound]\label{thm:lower}
For independent and identically distributed values on three points,
the following hold.
\begin{enumerate}
\item There is a family for which the minimum menu size at \(99\%\)
of optimal revenue is \(\Theta(m^7)\). Every finite menu attaining this target has
\(\Omega(m^7)\) options involving at least seven items each.
A menu of size \(O(m^7)\) with at most seven items per option suffices.
\item There is an absolute constant \(c_{\rm deg}>0\) with the
following property. For each sufficiently small loss
\(\varepsilon>0\), set the degree lower bound to
\[
 g_\varepsilon=\left\lfloor c_{\rm deg}\,\varepsilon^{-2/3}
                   \log^{1/3}(1/\varepsilon)\right\rfloor .
\]
Then there is a family on which every finite menu earning at least
\((1-\varepsilon)R\) has \(\Omega_\varepsilon(m^{g_\varepsilon})\)
options involving at least \(g_\varepsilon\) items each.
\end{enumerate}
In both cases the three values can be \(0,1,H\) with \(H\) an
integer depending only on the loss. The probabilities may
depend on \(m\). Each item has a rational
marginal list of \(O_\varepsilon(\log m)\) bits. The bounds hold for all sufficiently large \(m\).
\end{theorem}

For the family in part~1, six books per lottery fall short
even with every combination available. Seven suffice, and the
smallest menu has order \(m^7\).

Part~2 rules out an efficient PTAS (EPTAS) that lists the entire menu.
The running time of an EPTAS is polynomial in the input length
with a degree independent of the loss. Fix a rational loss for
which \(g_\varepsilon\) exceeds that degree. The input has only
\(O_\varepsilon(m\log m)\) bits, so even writing one symbol per
option would exceed the time bound. The lower bound
does not cover algorithms that return just the revenue or an
implicit description.

We prove Theorem~\ref{thm:lower} in Section~\ref{sec:degree-lower}.
We first bound how much a cheap lottery costs the seller when
one item has a high value.

\subsection{What a cheap lottery costs the seller}\label{sec:cheap}

Two parameters determine the distribution. A positive rational
\(\lambda\) sets the expected number of items worth 1 when none
has high value. The factor \(0<\varphi<1\) scales the probability
of a high value. We first let the high value grow with \(m\) to
compute limiting revenues, then bound the error from keeping it fixed.

Independently for each item, set \(V_i=m\) with probability
\(\lfloor m\lambda\varphi\rfloor/m^3\). Otherwise set \(V_i=1\)
with probability \(\lambda/m\) and \(V_i=0\) with the remaining
probability. Throughout this section \(m\) tends to infinity
with the parameters fixed. Selling only at price \(m\) earns
\(\lambda\varphi+o(1)\).

For a finite menu \(M\), write \(a_i=a_i(M_{\le 1})\) for the
delivery cap of item \(i\) among cheap options.
Conditional on no high value, let \(\mathcal I\) be the set of
items worth 1. Write \(a(\mathcal I)=\sum_{i\in\mathcal I}a_i\) for
the sum of their caps. The buyer's payment in this case is
\(P_{\rm low}=p_M(\ind_{\mathcal I})\), where \(\ind_{\mathcal I}\)
is the vector with ones on \(\mathcal I\) and zeros elsewhere.
Expectations involving \(\mathcal I\) or \(P_{\rm low}\) use this conditional law.

The larger the chance of receiving \(i\) cheaply, the less the
seller can collect for certainty when \(i\) is worth \(m\).
In our upper bound this reduces the high-price revenue
\(\lambda\varphi\) by \(\varphi\E a(\mathcal I)\).
More precisely, we claim that
\begin{equation}\label{eq:charge}
 \Rev_V(M)\le\lambda\varphi+\E[P_{\rm low}-\varphi a(\mathcal I)]+o(1),
 \qquad P_{\rm low}\le\min\{1,a(\mathcal I)\}.
\end{equation}
With no high value, individual rationality bounds the payment by 1.
The chosen option is therefore cheap, so its gross value is
at most \(a(\mathcal I)\). If \(i\) is the unique item worth
\(m\), a cheap option gives utility at least \(ma_i-1\).
The buyer therefore pays at most \(m(1-a_i)+1\). Two or more high
values occur with probability \(O(m^{-2})\), and payment never
exceeds \(m\). Summing these bounds gives~\eqref{eq:charge}
uniformly in \(M\), since \(\E a(\mathcal I)=(\lambda/m)\sum_i a_i\).

\paragraph{Offering a choice of subsets.}
Let the integer \(j\ge1\) limit the number of items in each
cheap lottery. For \(0<z\le\lambda\), choose \(\lfloor zm/\lambda\rfloor\)
items, a fraction approaching \(z/\lambda\) of all items. Conditional on no high value, the expected number of ones
among them tends to \(z\). For every nonempty subset of at most
\(j\) chosen items, offer probability \(1/j\) on each member
at a price equal to the sum of these probabilities. Offer each item
for sure at \(m-(m-1)/j\) if chosen and at \(m\) otherwise.

With no high value, a buyer who values \(j'\) of the chosen items
at 1 pays \(\min\{1,j'/j\}\). These purchases give zero utility,
and the buyer breaks ties in favor of the highest price.
With a unique high value on a chosen item, the most a cheap
lottery can give in utility is \((m-1)/j\). Buying that item
for sure gives exactly this utility. A unique high value outside
the chosen set yields a sale at \(m\).

Write \(\mathsf{Pois}(z)\) for a Poisson random variable of mean \(z\) and
\(\mathcal P_j(z)=\Pr(\mathsf{Pois}(z)\le j)\) for its cumulative probability
through \(j\), with \(\mathcal P_{-1}=0\). Let \(\mathcal R_j(z)\)
be the limiting revenue of this menu, suppressing its dependence
on \(\lambda,\varphi\). The menu has \(O(m^j)\) options including
exit. By the \technique{Poisson limit theorem},
\begin{equation}\label{eq:poisson-menu}
\begin{aligned}
 \mathcal R_j(z)
 &=\lambda\varphi+\E\min\{1,\mathsf{Pois}(z)/j\}-\varphi z/j\\
 &=\lambda\varphi+1-\mathcal P_j(z)
               +(z/j)(\mathcal P_{j-1}(z)-\varphi).
\end{aligned}
\end{equation}
The last equality follows by summing the Poisson probabilities
through \(j\). For example, \(j=2\) gives both a half chance of
one item for half a dollar and an equal chance of either of two
items for a dollar.

\subsection{How much can a short menu earn?}\label{sec:ranked}

Even with identical marginals a seller can save options by
offering cheap lotteries on only part of the catalogue. We
determine the best fraction of items to include.

\begin{lemma}\label{lem:ranked}
For an integer \(j\ge1\), if \(\mathcal P_{j-2}(\lambda)\le\varphi\le
\mathcal P_{j-1}(\lambda)\), then \(R\to\mathcal R_j(\lambda)\).

Now fix an integer threshold \(\ell\ge1\) for the number of
items in a cheap option. Suppose \(0<\lambda_0<\lambda\) satisfies
\(\mathcal P_{\ell-1}(\lambda_0)=\varphi\).
Every sequence of finite menus with only \(o(m^{\ell+1})\) cheap
options involving more than \(\ell\) items satisfies
\[
 \limsup_{m\to\infty}\Rev_V(M)\le\mathcal R_\ell(\lambda_0).
\]
The construction in~\eqref{eq:poisson-menu} with \(j=\ell\) and
\(z=\lambda_0\) attains this bound in the limit with
\(O(m^\ell)\) options.
\end{lemma}

\begin{proof}
We first average the caps to bound unrestricted revenue.
For the second bound we need their order.

\proofstep{Allowing all subsets}
Conditional on \(|\mathcal I|\), the set is uniform. By
\technique{Jensen's inequality} in~\eqref{eq:charge}, we can bound
the expected payment \(\E P_{\rm low}\) by \(\E\min\{1,|\mathcal I|\bar a\}\),
where \(\bar a=m^{-1}\sum_i a_i\) is the average cap.
Along any subsequence with \(\bar a\to\bar a_\infty\),
the upper bound on revenue thus tends to
\[
 \lambda\varphi+\E\min\{1,\bar a_\infty \mathsf{Pois}(\lambda)\}
     -\bar a_\infty\lambda\varphi .
\]
Replacing \(\bar a\) by \(\bar a_\infty\) costs at most
\(\lambda|\bar a-\bar a_\infty|\) in the expectation.
At \(\bar a_\infty=1/j\) the left and right slopes of this
concave function on the nonnegative line
are \(\lambda(\mathcal P_{j-1}(\lambda)-\varphi)\) and
\(\lambda(\mathcal P_{j-2}(\lambda)-\varphi)\), respectively.
The assumed signs give the maximum there, also for \(j=1\).
Compactness of \([0,1]\), the finite-menu reduction~\eqref{eq:finite}
and the construction in~\eqref{eq:poisson-menu} give the first claim.

\proofstep{Counting the largest caps}
Let \(a^{[\ell]}(\mathcal I)\) be the sum of the largest
\(\min\{\ell,|\mathcal I|\}\) caps in \(\mathcal I\).
Fix a probability threshold \(\upsilon>0\). An option gives probability greater
than \(\upsilon\) to at most \(1/\upsilon\) items. By independence
and a \technique{union bound}, the probability that some cheap
option gives this much to \(\ell+1\) items in \(\mathcal I\) is at most
\[
 o(m^{\ell+1})\bigl(\lambda/(m\upsilon)\bigr)^{\ell+1}=o(1).
\]
Off this event, the buyer pays at most
\(a^{[\ell]}(\mathcal I)+\upsilon|\mathcal I|\).
Since \(P_{\rm low}\le1\) and \(\E|\mathcal I|=\lambda\), letting \(m\)
grow and then sending \(\upsilon\) to zero gives
\begin{equation}\label{eq:top-caps}
 \E P_{\rm low}\le \E\min\{1,a^{[\ell]}(\mathcal I)\}+o(1).
\end{equation}

We order the items by decreasing cap, breaking ties by index.
We count the items worth 1 at the front of this list because
once we find \(\ell\) of them, no later item is needed in
\(a^{[\ell]}(\mathcal I)\). We take the first
\(\lfloor \lambda_0m/\lambda\rfloor\) items as a group and let
\(B_{\rm first}\) count its members in \(\mathcal I\).
With this choice, \(\Pr(B_{\rm first}<\ell)\) tends to
\(\varphi\), the coefficient of the deduction in~\eqref{eq:charge}.

When \(B_{\rm first}>\ell\) we use the bound 1
in~\eqref{eq:top-caps}. Otherwise we count the caps of all members
in this first group. To get an upper bound when
\(B_{\rm first}<\ell\), we also count every member outside it.

We now fix an item and condition on its membership in \(\mathcal I\).
For an item in the first group, we count its cap when at most
\(\ell-1\) other items in that group belong to \(\mathcal I\).
For an item outside the group, we count its cap in the upper
bound when at most \(\ell-1\) items in the whole group
belong to \(\mathcal I\).
Both probabilities tend to \(\mathcal P_{\ell-1}(\lambda_0)=\varphi\).
There are only these two probabilities and \(\E a(\mathcal I)\le\lambda\).
Consequently
\[
 \E P_{\rm low}\le 1-\mathcal P_\ell(\lambda_0)+
                \varphi\E a(\mathcal I)+o(1).
\]
The cap term cancels the deduction in~\eqref{eq:charge}.
The construction in~\eqref{eq:poisson-menu} with \(j=\ell\)
and \(z=\lambda_0\) attains equality in the resulting bound
\[
 \limsup_{m\to\infty}\Rev_V(M)\le
 \lambda\varphi+1-\mathcal P_\ell(\lambda_0)=\mathcal R_\ell(\lambda_0).
 \qedhere
\]
\end{proof}

For the example with two-item lotteries take \(\lambda=2\),
\(\ell=1\), \(\lambda_0=\log 3\) and \(\varphi=1/3\).
Lemma~\ref{lem:ranked} gives optimal limiting revenue
\(4/3-2e^{-2}\). With \(o(m^2)\) options the best limiting
revenue is \((4-\log 3)/3\), a loss of about \(9\%\).
The matching short menu prices the first
\(\lfloor m(\log 3)/2\rfloor\) items at one dollar each
and the rest at \(m\) dollars each.

\paragraph{The cost of limiting the number of books.}
For a bound of \(\ell\) books per lottery, the second part of
Lemma~\ref{lem:ranked} applies regardless of menu size.
Figure~\ref{fig:loss} compares its sharp bound with the first part
on ten examples. The distribution changes with \(\ell\), so each
point gives a lower bound on the worst loss at that limit.
At \(j=3\ell\), each example satisfies the inequalities
\(\mathcal P_{j-2}(\lambda)\le\varphi\le\mathcal P_{j-1}(\lambda)\)
in the first part of the lemma.
We can check these inequalities and the rounding in the figure by bounding
\(e^z\) between its degree-130 Taylor sum and that sum plus
the next term divided by \(1-z/132\), since \(z\le37.5\).

\begin{figure}[!htb]
\centering
\includegraphics[width=.94\linewidth]{figures/support-loss.pdf}
\caption{Limiting revenue loss from allowing at most \(\ell\) items
per lottery. Each point uses a different distribution with high
value \(m\). The loss is \(1-\mathcal R_\ell(\lambda_0)/
\mathcal R_{3\ell}(\lambda)\) for the example with
\(\lambda_0=3\ell/2\) (\(4/3\) at \(\ell=1\)),
\(\lambda=5\lambda_0/2\) and
\(\varphi=\mathcal P_{\ell-1}(\lambda_0)\).
The dashed line marks a loss of \(1\%\).}
\label{fig:loss}
\end{figure}

\subsection{Keeping all values bounded}\label{sec:fixed-high}

Theorem~\ref{thm:lower} needs a high value that depends only on
the loss. We now replace the high value \(m\) by a fixed integer
\(H>1\) and bound the change in revenue.

Write \(w_0=\lambda\varphi\) for the limiting revenue from selling
only at the high price \(m\). We give the value \(H\) probability
\(\lfloor m w_0\rfloor/(m^2 H)\) and keep the conditional chance
\(\lambda/m\) of a one. For fixed \(H\), each upper bound on
limiting revenue in Lemma~\ref{lem:ranked} holds for the limit
superior with an extra
\[
 e_H=w_0(1+w_0)/H .
\]
For each matching construction the limit inferior falls short
of its original bound by at most \(e_H\).

Indeed, the contribution with no high item is at most \(\E P_{\rm low}\).
With just one high item \(i\), payment is at most \(H(1-a_i)+1\).
As in~\eqref{eq:charge}, the terms \(H(1-a_i)\) contribute at
most \(w_0-\varphi\E a(\mathcal I)\) in expectation.
The extra unit of payment contributes at most \(w_0/H\).
Two or more high items contribute at most
\(w_0^2/(2H)\) by counting pairs and bounding payment by \(H\).
The conditional law of \(\mathcal I\) is unchanged, so the
same bounds on low payments apply.

In the subset construction use \(H\) in place of \(m\) in the
prices. The loss from weighting the low payments by the probability
of no high item is at most \(w_0/H\). For each item the probability
that all other items are low is at least \(1-w_0/H\). Counting
only sales with a unique high item therefore costs at most
\(w_0^2/H+o(1)\) relative to the high-price term in~\eqref{eq:poisson-menu}.
Here the \(o(1)\) accounts for the integer part in the probability.

\subsection{From lost revenue to the degree}\label{sec:degree-lower}

\begin{proof}[Proof of Theorem~\ref{thm:lower}]
Whenever the upper bound on short-menu revenue is strictly
below the target fraction of a feasible revenue, with a gap
that persists in the limit, the seller needs
\(\Omega(m^{\ell+1})\) cheap options involving more than
\(\ell\) items. Otherwise Lemma~\ref{lem:ranked} and the bounds of
Section~\ref{sec:fixed-high} would apply along
a subsequence on which their number is \(o(m^{\ell+1})\).

\proofstep{Seven books per lottery}
We take \(\lambda=20\), \(\ell=6\), \(\lambda_0=9\) and
\(\varphi=\mathcal P_5(9)\).
Since \(\mathcal P_{14}(20)<\varphi<\mathcal P_{15}(20)\),
the optimal revenue when the high value is \(m\) tends to
\(\mathcal R_{16}(20)\).
Substitution in~\eqref{eq:poisson-menu} gives
\[
 \mathcal R_6(9)<3.1071,\qquad
 3.1437<\mathcal R_{16}(20)<3.1438,\qquad
 \mathcal R_7(10)>3.1142 .
\]
For these strict comparisons one can use
\(2.7182818<e<2.7182819\) in the finite sums.
Thus \(99\%\) of the limiting optimum lies strictly between
\(\mathcal R_6(9)\) and \(\mathcal R_7(10)\).
With \(H=10^6\) we have \(e_H\le0.00042\), so even after adding
\(e_H\) to each upper bound and subtracting it from each lower
bound both comparisons are strict. Thus the seller needs
\(\Omega(m^7)\) such options, and the construction with \(j=7\)
on half the items suffices.

\proofstep{Decreasing the loss}
Appendix~\ref{app:rate} chooses \(\lambda,\lambda_0,\varphi\)
and \(j\) for each large \(\ell\) so that
\[
 1-\frac{\mathcal R_\ell(\lambda_0)}{\mathcal R_j(\lambda)}
 \ge c_0\,\frac{\sqrt{\log\ell}}{\ell^{3/2}}
\]
for an absolute \(c_0>0\).
With \(\ell=g_\varepsilon-1\) and \(c_{\rm deg}\) small enough, this is
strictly greater than \(\varepsilon\).
We fix these parameters and choose \(H\) large enough that
\(\mathcal R_\ell(\lambda_0)+e_H<
(1-\varepsilon)(\mathcal R_j(\lambda)-e_H)\).
The two bounds in Section~\ref{sec:fixed-high} give the required
gap as \(m\) grows.
\end{proof}

\section{A Smaller Degree for Identical Distributions}\label{sec:iid}

The lower bound in Theorem~\ref{thm:lower} uses identical
distributions. Under this same assumption we can bound both
the degree and the number of items in each lottery by a
polynomial in the inverse loss. We use the price intervals
of Section~\ref{sec:interval} and construct the low-price menu
directly from the buyer's ordered values.

\begin{theorem}[Identical distributions]\label{thm:iid}
For independent and identically distributed values,
\(C_\varepsilon=O(\varepsilon^{-4})\) suffices in
Theorem~\ref{thm:menu}. For every fixed rational
\(0<\varepsilon<1\), the seller can compute such a menu
explicitly in deterministic polynomial time from finite
rational marginal lists.
\end{theorem}

A uniform lottery over the buyer's hundred favorite books
puts probability \(1/100\) on the favorite and the rest on a
uniform lottery over the next 99 books. We use this decomposition
on long lists and shorten only the second lottery. For the
low-price menu the buyer need only report the highest few rounded
values in order. We count every assignment of their ranks to items.

\begin{proof}
We replace long uniform lotteries over ranks by shorter ones.
We treat the first rank separately so that the approximation
error involves only the remaining values.

\proofstep{Averaging over permutations}
Use the scale and intervals of Section~\ref{sec:interval} with
\(t=\varepsilon/24\). Recall that \(X^\circ\) has the law of the
normalized values conditional on \(D_1<T\), an event of probability
\(\pi_T\). Its coordinates are still independent and identically
distributed. The \(R_i(T)\) are equal. For the comparison interval
in~\eqref{eq:interval} we may therefore make \(M_0\) symmetric.
We choose one option from each permutation of \(M_0\) and
average both allocations and prices. We offer all such averages.
The buyer can maximize utility and break ties in favor of a
higher price separately in each copy. By symmetry, expected
revenue is unchanged. Each cap becomes the
mean of the original caps, preserving \(H_T\).
This averaging is only for the proof.

Parentheses in subscripts denote ranks. For a realization \(v\)
of \(X^\circ\), let \(v_{(j)}\) be the \(j\)th largest value.
For an allocation \(x\), let \(x_{(j)}\) be the \(j\)th largest
probability. By the \technique{rearrangement inequality}, the best
gross value over all permutations of \(x\) is \(\sum_j v_{(j)}x_{(j)}\).
We will keep at most \(d_*\) ranks besides the favorite and
scale the probabilities by \(\omega_{\rm ord}\) to leave room for a
small increase at rank 1. We take
\[
 d_*=\ceil{(64/t^2)^2},\qquad \omega_{\rm ord}=d_* /(d_*+1).
\]

\proofstep{Approximating all long averages at once}
All expectations in this step are under the law of \(X^\circ\).
For \(1\le j<m\), let \(A_j\) be the mean of the values at
ranks 2 through \(j+1\). For a threshold \(y\), let \(n_{\ge y}\)
count values at least \(y\) and let \(\mu(y)=\E n_{\ge y}\) be its
mean. After we remove the favorite, \((n_{\ge y}-1)_+\) values
still reach \(y\), where \(u_+=\max\{u,0\}\).
The \technique{tail integral formula} gives
\[
 A_j=\int_0^\infty\frac{\min\{j,(n_{\ge y}-1)_+\}}{j}\,dy .
\]
We approximate every \(A_j\) by replacing \(n_{\ge y}\) with its
expectation up to \(y=2\). Beyond 2, a contribution requires
two items to reach \(y\), so we can bound the omitted part
using independence and~\eqref{eq:common}.
Write \(\widetilde A_j\) for this deterministic approximation
to \(A_j\) and \(\mathcal E\) for the largest error over long lists.
Thus
\[
 \widetilde A_j=\int_0^2\frac{\min\{j,(\mu(y)-1)_+\}}{j}\,dy,
 \qquad \mathcal E=\max_{d_*\le j<m}|A_j-\widetilde A_j|,
\]
where an empty maximum is zero. The sequence \(\widetilde A_j\)
is nonincreasing since the integrand is nonincreasing in \(j\).

Below 2 the integrands differ, simultaneously for \(j\ge d_*\),
by at most
\[
 \frac{|n_{\ge y}-\mu(y)|}{\max\{d_*,(\mu(y)-1)_+\}} .
\]
Indeed, when \(\mu(y)-1>j\) the integrand for \(\widetilde A_j\) is already
one, and any shortfall is at most
\((\mu(y)-n_{\ge y})_+/(\mu(y)-1)\).
Since \(\Var n_{\ge y}\le\mu(y)\), the expected bound is at most
\(\sqrt{2/d_*}\).
Above 2, conditioning each value to be below \(T\) only reduces
its upper tail. By independence and~\eqref{eq:common},
\(\E(n_{\ge y}-1)_+\le\E\binom{n_{\ge y}}2\le2/y^2\).
Integrating gives
\begin{equation}\label{eq:rank-error}
 \E[\mathcal E]\le2\sqrt{2/d_*}+1/d_*\le4/\sqrt{d_*}.
\end{equation}

\proofstep{Keeping the favorite separate}
Leaving \(x_{(1)}\) in place, we decompose the remaining allocation
into uniform lotteries on ranks 2 through \(j+1\), each with mass
\(j(x_{(j+1)}-x_{(j+2)})\) for \(1\le j<m\), taking \(x_{(m+1)}=0\).
For \(j>d_*\) we replace each such lottery by one on ranks
2 through \(d_*+1\). If \(\widetilde A_{d_*}>0\), we multiply the
mass by \(\widetilde A_j/\widetilde A_{d_*}\le1\) to preserve its
approximate value. If \(\widetilde A_{d_*}=0\), monotonicity and
nonnegativity give \(\widetilde A_j=0\), so we
drop the mass. In either case the change in gross value per
unit of original mass is at most \(2\mathcal E\).

To keep the largest probability at rank 1, we multiply the
resulting probabilities by \(\omega_{\rm ord}\) and add \(1-\omega_{\rm ord}\)
to rank 1. Write \(x'\) for this allocation.
The probabilities from rank 2 onward remain nonincreasing.
All replacements together add at most \(\omega_{\rm ord}/d_*=1-\omega_{\rm ord}\)
to rank 2 when it exists. Thus rank 1 remains first, the cap
rises by at most \(1-\omega_{\rm ord}\), and the total is at most one.
For every option, including the old exit,
\[
 \left|\sum_{j=1}^m v_{(j)}\big(x'_{(j)}-\omega_{\rm ord} x_{(j)}\big)
        -(1-\omega_{\rm ord})v_{(1)}\right|\le2\mathcal E .
\]
The gain \((1-\omega_{\rm ord})v_{(1)}\) is common to all options.

\proofstep{Pricing the ordered reports}
We keep the first \(n_*=\min\{m,d_*+1\}\) ranks.
We cap all but the first value at \(8/t^2\) and round all
values down to multiples of \(\rho=t^2/2\).
This understates the gross value of each transformed option by
at most \(\rho+(v_{(2)}-8/t^2)_+\), taking \(v_{(2)}=0\) if \(m=1\).
The bound on pairs in Step~2 gives expected error at most
\(\rho+t^2/4\).

We multiply each price by \((1-t)\omega_{\rm ord}\) and restore free exit.
The transformed old exit already offers nonnegative utility
for free. Comparing the old and new choices as
in~\eqref{eq:discount} cancels the common gain on rank 1.
The approximation errors for the two options and the one-sided
rounding error together cost at most
\(4\E[\mathcal E]+\rho+t^2/4\le t^2\) by~\eqref{eq:rank-error}.
Thus expected payment on the reports is at least
\((1-t)\omega_{\rm ord}\Rev_{X^\circ}(M_0)-t\).

The program for ordered reports uses a common upper bound
\(c_{\rm ord}\in[0,1]\) on all delivery caps. Write \(F_{\rm ord}\)
for the expected payment on these reports under \(X^\circ\).
In each interval we maximize
\(\pi_T F_{\rm ord}+(1-c_{\rm ord})R_\Sigma(T)\).
For each report of positive probability we choose a price in
\([0,L]\) and \(n_*\) nonnegative delivery probabilities in
nonincreasing order. Their sum is at most one and the first
is at most \(c_{\rm ord}\).
We impose individual rationality for each report and incentive
compatibility for each pair. Listing all permutations implements these
constraints by the rearrangement inequality. Conversely, taking
each report's preferred option in the transformed menu gives a
feasible solution.

Let \(Q_{\rm ord}\) be the largest optimum of the ordered programs
over all intervals. By~\eqref{eq:interval} and~\eqref{eq:weights},
\[
 Q_{\rm ord}\ge(1-t)\omega_{\rm ord}\big((1-2t)r-t\big)-t-(1-\omega_{\rm ord})R_\Sigma(T)
 \ge(1-8t)r ,
\]
where the tail sum is for the comparison interval.
Discounting the winning solution by \(1-t\) when returning to
the true values costs at most another \(t\) beyond the discount
by the same one-sided rounding bound. Low revenue weighted by
\(\pi_T\) plus the tail credit is at least
\((1-t)Q_{\rm ord}-t\ge(1-10t)r\).
Use \(c_i=c_{\rm ord}\) for every item in~\eqref{eq:realize}
to obtain the revenue guarantee.

\proofstep{Counting and computing}
The top value uses the \(J\) grid points of Section~\ref{sec:objective}.
The remaining ordered values have \(O(t^{-4})\) possible symbols,
so their multiplicities have at most \((m+1)^{O(t^{-4})}\)
possibilities. Since \(\log J=O(t^{-1}\log(1/t))\), listing
at most \(m^{n_*}\) permutations per option, exit and the single-item
offers gives the claimed bounds on size and support.

For computation, enumerate the \(n_*\) highest rounded values
before capping, at most \(J^{n_*}\) lists. For each list the
counts strictly above its last value are prescribed. At that
value the count must be at least its multiplicity in the list.
Sum the multinomial probabilities over this last count, pooling
all smaller values in one cell. Capping and rounding the ranks
then gives the desired report, since rounding down commutes with
taking a minimum if the threshold is rounded down too.
The product of the marginal denominators gives a common
denominator of polynomial bit length for these probabilities
and their sums.
Rational linear programming and expansion give the explicit menu.
\end{proof}

\section{Computing the Menu for Different Distributions}\label{sec:algorithm}

We return to arbitrary independent values. In the proof of
Lemma~\ref{lem:grid}, the groups in Section~\ref{sec:group}
depend on the menu we want to approximate. Searching over these
groups could take exponential time. We need only the levels,
the reserve and a bound on how many items a report can list above their levels. We can compute
all three before solving a linear program.

\begin{theorem}[Computing a near-optimal menu]\label{thm:computation}
For every fixed rational \(0<\varepsilon<1\), given finite lists
of rational values and probabilities for the independent items,
a deterministic algorithm outputs an explicit rational menu
satisfying Theorem~\ref{thm:menu} in time polynomial in the total
input length.
\end{theorem}

With two values per item, for example, we can work directly
from the \(2m\) entries in the lists without enumerating
the \(2^m\) possible value vectors.

\begin{proof}
We compute the coefficients of~\eqref{eq:objective} from the
marginal lists and then bound their bit lengths.

\proofstep{Computing the coefficients}
To find the common-price revenue \(s_0\), try every positive
support point of every item as a common price. Between consecutive
points the sale probability is constant up to and including the
right endpoint. At price \(y\) the probability of no sale is
\(\prod_i\Pr(V_i<y)\). If every value is zero we return exit.

For each interval in Section~\ref{sec:interval}, enumerate the
normalized support points of each item at or above \(T\) to
obtain \(R_i(T)\) and an attaining price whenever the weight
is positive. An empty list gives weight zero. The probabilities
below \(T\) give \(\pi_T\) by multiplication. For each item \(i\),
condition its list on \(\widetilde V_i<T\) and round the values
down to obtain the grid marginals.

Use Section~\ref{sec:levels} to form \(E,A,U\), the levels
and \(K\). For each assignment of grid values to \(E\), enumerate
the sets \(S\subseteq U\) of size at most \(K\). Assign each
\(i\in S\) a grid value above \(b_i\) and set \(w_i=b_i\) on
\(U\setminus S\). With \(w_*=b_*\) this gives a candidate report
\(w\) with \(S(w)=S\). By independence its probability is
\begin{equation}\label{eq:mass}
 \Pr(W=w)=
 \prod_{i\in E\cup S(w)}\Pr(X_i=w_i)
 \prod_{i\in U\setminus S(w)}\Pr(X_i\le b_i).
\end{equation}
The reserve drops out because the report always gives the
auxiliary item the same value. Discard reports of zero probability.
With at most \(n_0\) candidates by~\eqref{eq:reports}, the program
has \(O((m+1)(n_0+1))\) variables and
\(O((m+1)(n_0+1)+n_0^2)\) constraints. Solve~\eqref{eq:objective}
for each interval and use the solution attaining the largest
objective value \(Q\) as in Sections~\ref{sec:objective} and~\ref{sec:sell}.

\proofstep{Bounding the bit length}
For fixed \(\varepsilon\) the intervals, grid sizes and bounds
in~\eqref{eq:recursion}--\eqref{eq:constants} are constants.
We can use the product of the input denominators within a
marginal as a common denominator. Bit lengths add across the
products in~\eqref{eq:mass}, so normalization, conditioning and
the objective coefficients have polynomial bit length.
Polynomial-time \technique{rational linear programming} gives an optimal
solution of polynomial bit length. Expanding the reserve draws,
discounting and restoring the units preserve this bound.
By~\eqref{eq:count} we can write out the entire menu in
polynomial time.
\end{proof}

\Needspace{20\baselineskip}
\section{Discussion}\label{sec:discussion}

For a seller who wants 99\% of optimal revenue, limiting the
number of books in each lottery can be more costly than limiting
the length of the menu. Theorem~\ref{thm:menu} gives a polynomial
bound on the length. On some catalogues no list of lotteries
over at most six books suffices, however long it is. The degree needed for an explicit
list grows as the loss falls, even when the buyer can use any
fixed number of items (Appendix~\ref{sec:capacity}).

The general bound is too large for direct use. At 99\% revenue
the last grid alone has more than \(10^{31569}\) points before
the recursion in~\eqref{eq:recursion}.

\paragraph{How fast must the degree grow?}
Theorem~\ref{thm:lower} gives a lower bound of order
\(\varepsilon^{-2/3}\log^{1/3}(1/\varepsilon)\).
For identical distributions Theorem~\ref{thm:iid} gives
\(O(\varepsilon^{-4})\). How fast does the smallest sufficient
degree in \(m\) grow with \(1/\varepsilon\) even in that case?
For different marginals, can a polynomial in \(1/\varepsilon\)
replace our triply exponential upper bound?

\paragraph{Can the seller compute a shorter description?}
Is there an EPTAS that outputs an implicit menu, together with
an efficient way to find the buyer's preferred option?
The cost of listing all options no longer rules this out.

\Needspace{22\baselineskip}
\section*{AI Use Statement}
\addcontentsline{toc}{section}{AI Use Statement}

We used Codex and Claude to search the literature, develop the
menu and algorithm, look for counterexamples, write Python code,
draft and review proofs, and prepare figures.

We noticed that here, as in our work on additive buyers~\cite[Sections~5
and~6]{lsx26}, the gain from a false report can depend on which item
rises in value. We proposed adapting our weighted sampling argument
by drawing once per group for all reports, choosing only among
items worth exactly the group's common level.

We used Codex to explore why equality matters. If Book~1 starts
at six dollars, naming a ten-dollar book raises the utility of
the nine-dollar option by two dollars. Exit still gives higher
utility. Section~\ref{sec:common} compares
all reports. Section~\ref{sec:forcing} gives the sampling weights.

We compared the original and compressed linear programs on a
six-item example with \(144\) value vectors. We then expanded
the reserve draw and computed the payment at every vector.
With SymPy we checked~\eqref{eq:deviation} for all \(16\) patterns
of reports above or at the level in four groups. On a separate five-item example
we checked the density in~\eqref{eq:density} and its variance
using exact rational arithmetic. We used Z3 and cvc5 to check
ten scalar inequalities. The proofs of Theorems~\ref{thm:menu}
and~\ref{thm:computation} do not rely on these computations.

For the lower bound we proposed the three possible values and
the comparison with lotteries over pairs. We used Codex to
analyze asymmetric menus, derive the bound for larger subsets
and check the numerical inequalities and the points in
Figure~\ref{fig:loss} with rational arithmetic. We also used
Codex to analyze a fixed upper bound on values, compression
under a price ceiling, averages of ordered values and the
extension to several items.

A separate AI review found that removing subsidies from an infinite
menu can leave the buyer without a best option. In
Appendix~\ref{app:finite} we take the limit only after the buyer
has chosen from each finite list.

\clearpage
\begingroup
\small
\bibliographystyle{alpha}
\bibliography{references}
\endgroup

\clearpage
\appendix
\section{Omitted Proofs}\label{app:proofs}

\subsection{Proof of the finite-menu reduction\texorpdfstring{~\eqref{eq:finite}}{}}\label{app:finite}

\begin{proof}
Each finite menu implements a truthful mechanism. Conversely,
fix a truthful, individually rational mechanism. For each report
take the expected payment and keep a favorite item of that report
from each nonempty set delivered. Truthful utility is unchanged
and no deviation gains value.

We list exit followed by a countable dense subset of the nonnegative-price
options. Fix a discount \(0<t<1\). Let \(M_n\) be the menu
of the first \(n\) entries, or all if fewer, at \(1-t\)
times their prices.

Fix a type \(v\) with original utility \(u\) and payment \(p(v)\ge0\).
By density, in each prefix we can choose a reference option whose
undiscounted price \(p_n\) tends to \(p(v)\) and whose utility
shortfall \(d_n\) relative to \(u\) tends to zero. Let \(p'_n\)
be the undiscounted price of the option chosen in \(M_n\).
Incentive compatibility and individual rationality bound its
undiscounted utility by \(u\). Comparing with the reference
option after the discount gives
\[
 u+t p'_n\ge u-d_n+t p_n .
\]
Hence \(\liminf_n p_{M_n}(v)\ge(1-t)p(v)\). If \(p(v)<0\),
the same bound follows from nonnegative payments in every \(M_n\).
\technique{Fatou's lemma} gives
\(\liminf_n\Rev_V(M_n)\ge(1-t)\E[p(V)]\).
Let \(t\downarrow0\) and take the supremum over mechanisms.
\end{proof}

\subsection{The degree bound in Theorem~\ref{thm:lower}}\label{app:rate}

\begin{proof}
Recall the threshold \(\ell\) in Lemma~\ref{lem:ranked}. The
comparison allows \(o(m^{\ell+1})\) cheap options involving
more than \(\ell\) items. We choose the first group of items
so that the probability of exactly \(\ell\) ones
there is of order \(1/\ell\). We then offer larger lotteries on
all items, where the probability of too few ones will
be smaller. Let \(h_\ell\) be the excess of the first group's limiting
mean \(\lambda_0\) over \(\ell\). For each large \(\ell\) take
\[
 h_\ell=\left\lceil\sqrt{\ell\log\ell}\right\rceil,\quad
 \lambda_0=\ell+h_\ell,\quad \varphi=\mathcal P_{\ell-1}(\lambda_0),
 \quad j=4\ell,\quad \lambda=j+3h_\ell.
\]
We work with the limiting revenues in~\eqref{eq:poisson-menu},
so \(m\) has already tended to infinity for each such choice.
Write \(\varrho_\ell=\Pr(\mathsf{Pois}(\lambda_0)=\ell)\).
By \technique{Stirling's formula} and the ratios of successive
Poisson masses,
\[
 \varrho_\ell=\frac{\exp(-h_\ell^2/(2\ell)+O(h_\ell^3/\ell^2))}
                   {\sqrt{2\pi\ell}}(1+o(1))
           \sim\frac{1}{\sqrt{2\pi}\,\ell},
 \qquad \varphi\le(\ell/h_\ell)\varrho_\ell .
\]
The \technique{Chernoff bound} gives
\(\Pr(\mathsf{Pois}(\lambda)<j)\le\exp(-9h_\ell^2/(2\lambda))
=\ell^{-9/8+o(1)}=o(\varrho_\ell)\).
Including all items in~\eqref{eq:poisson-menu} now gives
\[
 \mathcal R_j(\lambda)-\mathcal R_\ell(\lambda_0)
 \ge \varrho_\ell-(3h_\ell/j)\varphi-\Pr(\mathsf{Pois}(\lambda)<j)
 \ge \varrho_\ell/4-o(\varrho_\ell).
\]
Since \(\mathcal R_j(\lambda)\le1+\lambda\varphi
=O(\sqrt{\ell/\log\ell})\), for some absolute \(c_0>0\),
\[
 1-\frac{\mathcal R_\ell(\lambda_0)}{\mathcal R_j(\lambda)}
 \ge c_0\frac{\sqrt{\log\ell}}{\ell^{3/2}} .\qedhere
\]
\end{proof}

\Needspace{17\baselineskip}
\section{A Buyer Who Can Use Several Items}\label{sec:capacity}

For an integer \(1\le k\le m\), a buyer with \emph{\(k\)-demand}
values a set at the sum of its
\(k\) largest values, or all its values if it contains fewer
items. An option may deliver up to \(k\) distinct items.
The buyer still chooses one option. The constraint on total
delivery probability now bounds the expected number of items
by \(k\). We can keep the same reports and divide the auxiliary
allocation among a larger reserve.

\begin{corollary}[Fixed demand]\label{cor:capacity}
For each fixed positive integer \(k\), Theorems~\ref{thm:menu}
and~\ref{thm:computation} hold for \(k\)-demand with constants
also depending on \(k\). For all sufficiently small losses
depending on \(k\), the degree and support lower bounds in part~2
of Theorem~\ref{thm:lower} hold with independent, possibly different
marginals, each supported on a subset of \(\{0,1,H\}\) for
some \(H\) depending only on \(k\) and the loss.
\end{corollary}

For the lower bound we add \(k-1\) items worth one for sure.
These items contribute at most \(k-1\) to any low-price sale.
Charging more than \(k-1\) requires a positive probability of
delivering an original item.

\begin{proof}
We give the changes to the menu construction first, then show
why the lower bound survives the extra capacity.

\proofstep{Implementing the allocations}
In the reduction of Appendix~\ref{app:finite} we keep the
\(k\) favorite items under the report from each realized set, or all of them if fewer.
Truthful value is unchanged and no deviation gains.
An option now has gross value \(v\cdot x\) with
\(0\le x_i\le1\) and \(\sum_i x_i\le k\).

To implement any such vector, lay out consecutive half-open
intervals of lengths \(x_i\) in \([0,k)\). Shift the points
\(0,1,\ldots,k-1\) by the same uniform random amount in
\([0,1)\) and deliver the items whose intervals contain a shifted
point. Each interval contains at most
one point and is hit with probability \(x_i\).
The fractional parts of the endpoints divide \([0,1)\) into
at most \(m+1\) intervals with constant outcomes, so rational
allocation probabilities give an explicit rational lottery in polynomial time.
The finite-prefix argument is unchanged.

\proofstep{Preserving the caps}
In~\eqref{eq:constraints} bound the sum by \(k\), retain
\(q_i^w\le c_i\le1\) for the real items outside the reserve,
and interpret the auxiliary allocations \(q_*^w\) in the program
and \(\alpha_s\) in the intermediate menu of Section~\ref{sec:common}
as expected numbers of items. Each can now be as large as \(k\).
Use \(k_*=\ceil{k/\delta}\) in the reserve test and set
\(c_i=k/k_*\) on \(A\).
Even if a group receives more than one unit in total,
Section~\ref{sec:common} moves only the single coordinate
\(x^s_{I_g}\) to a named item. The other coordinates in that
group contribute to the auxiliary allocation. Groups are
disjoint, so no real item receives two such transfers.

Both moves to the auxiliary allocation in
Sections~\ref{sec:common} and~\ref{sec:complete} weakly decrease
the total. The value comparison~\eqref{eq:deviation} uses only
linearity. In the expansion, each of the \(k_*\) named reserve
items receives \(q_*^w/k_*\le k/k_*\le\delta\).
On~\eqref{eq:reserve} the intended report can realize the entire
auxiliary value, and no deviation can exceed its assigned value.
All probability errors still multiply the price bound \(L\).
This gives both parts of Lemma~\ref{lem:grid} with the new caps.

\proofstep{Separating prices}
We can still offer just single items, so~\eqref{eq:common}--\eqref{eq:weights}
hold. Each item is delivered at most once, leaving the envelope
measure in Lemma~\ref{lem:tail} with mass at most \(1-a_i\).
The other items contribute at most \(kD_2\) when \(i\) is largest.
Thus the error in~\eqref{eq:tail} becomes
\((L+k(4+4\log T))/T\).

With \(t=\varepsilon/24\), use \(\ceil{1/t}\) intervals
\((L,kT]\) starting at \(L=1\), with
\[
 T=1024k^2 L/t^3,\qquad L_{\rm next}=kT,\qquad
 \rho=t^2/(2k).
\]
The intervals cover the omitted payments because \(D_1<T\)
implies payment below \(kT\). As in~\eqref{eq:separation},
\(\log T\le\sqrt T\) gives a tail error at most \(t\).
Rounding changes gross value by at most \(k\rho=t^2/2\),
so~\eqref{eq:discount}--\eqref{eq:low} continue to hold with
\(2k\rho\) in the first inequality of~\eqref{eq:discount}.

In~\eqref{eq:sale} require every other value to be at most
\(t^2T/(2k)\). Failure has probability at most
\(2k/(t^2T)\le t\) by~\eqref{eq:common}, independently of item \(i\).
The other items now contribute at most \(t^2T/2\) in any low
option. The offer of \(i\) still beats all low options by at
least \(t^2T/2\), and its utility of at least \(t y_i\)
beats exit and every other single-item offer.
All added prices exceed \(L\) since \((1-t)tT>L\).
Equation~\eqref{eq:realize} follows. The counts in~\eqref{eq:count}
and the bit argument in Section~\ref{sec:algorithm} apply with
the new grid and reserve sizes, which depend only on \(k\) and
the loss.

\proofstep{Adding items of known value}
Fix a sufficiently small loss and put \(\ell=g_\varepsilon-1\)
as in Theorem~\ref{thm:lower}. Choose \(\lambda,\lambda_0,\varphi,j\)
as in Appendix~\ref{app:rate}. Use \(w_0=\lambda\varphi\)
and the error \(e_H\) from Section~\ref{sec:fixed-high}.
Apply that section's construction to \(n=m-k+1\) original items,
then add \(k-1\) items worth 1 for sure.
Attach all the new items to each original option, including
the old exit, and raise each price by \(k-1\). Restore free exit.
The old utilities are unchanged, so the tie rule raises the
payment by \(k-1\).

For a competing menu \(M\), let \(a_i=a_i(M_{\le k})\) be the cap
on original item \(i\) among options priced at most \(k\).
With no high value, let \(\mathcal I\) be the set of original
items worth 1 and put \(a(\mathcal I)=\sum_{i\in\mathcal I}a_i\).
The payment is at most
\(k-1+\min\{1,a(\mathcal I)\}\), since at most \(k-1\) units
come from the new items and total value is at most \(k\).
With a unique high item \(i\), a deviation gives utility at
least \(Ha_i-k\), so payment is at most \(H(1-a_i)+2k-1\).
Two or more high items have probability at most \(w_0^2/(2H^2)\)
and payment at most \(kH\).

Consider a sequence of menus with only \(o(n^{\ell+1})\) options
priced at most \(k\) that involve more than \(\ell\) original items.
For any fixed \(\upsilon>0\), an option gives probability above
\(\upsilon\) to at most \(k/\upsilon\) items. Thus the union bound
in Lemma~\ref{lem:ranked} still applies to the original items
for fixed \(k\). The same ordering and cancellation bound the
limit superior of revenue from these menus by
\(k-1+\mathcal R_\ell(\lambda_0)+O_{k,w_0}(1/H)\).
The construction earns at least
\(k-1+\mathcal R_j(\lambda)-e_H\) in the limit inferior.
In Appendix~\ref{app:rate} the added constant leaves the
denominator \(O(\sqrt{\ell/\log\ell})\) for each fixed \(k\)
once \(\ell\) is large enough. Hence the same absolute \(c_{\rm deg}\),
chosen sufficiently small, works in both results.
Fixing \(H\) after the loss as in Theorem~\ref{thm:lower}
preserves the strict gap, and \(m-k+1\sim m\).
\end{proof}

\paragraph{When does larger demand help?}
For every fixed \(k\) the degree must grow as the loss falls.
At \(k=m\), linear size suffices~\cite[Theorem~1]{lsx26}.
For which growth rates of \(k=k(m)\) can a single degree
suffice for all fixed losses?

Kothari et al.~\cite[Theorem~4.4]{kms19} give a PTAS for
fixed \(k\) and independent, identically distributed values.
For heterogeneous independent items, their bounded-value result
and reduction to bounded values give a quasipolynomial
scheme~\cite[Proposition~9.8 and Theorem~8.30]{kms19}.
Corollary~\ref{cor:capacity} gives a PTAS listing every option.

Chakarov et al.~\cite[Abstract]{cwx25} extend the approximation result of
Kothari et al.\ to multiple buyers who each want at most a
constant number of items. With independent items and a constant
number of buyers or items, their benchmark is the optimal
revenue among Bayesian incentive-compatible mechanisms.
Their quasipolynomial algorithm earns at least \(1-\varepsilon\)
times this benchmark. In the resulting mechanism, given a
buyer's own values, the expected gain from misreporting is at
most \(\varepsilon\) when the other buyers report truthfully.
Here the single buyer chooses a utility-maximizing option.

\Needspace{15\baselineskip}
\section{Samples and Revenue Queries}\label{sec:queries}

For a unit-demand buyer with independent values in a bounded
interval, the single-buyer theorem of Gonczarowski and
Weinberg~\cite[Theorem~3.2]{gw21} gives a polynomial sample
bound for learning an auction up to an additive loss. Their
Lipschitz condition holds because changing one item value by a
dollar changes the value of any set by at most a dollar.
For values in \([0,1]\), Guo et
al.~\cite[Theorem~9]{ghtz21} give a sample bound linear in the
number of items at fixed additive loss and confidence. Teng
and Wang~\cite[Theorems~1.1 and~1.2]{tw25} study learning the
best item prices in this setting, both from samples and from
queries that reveal whether a fresh value exceeds or equals a
specified price.

For a relative guarantee, samples can miss a rare value that
accounts for most of the revenue. This issue arises even for one
item~\cite[Theorem~4.7]{hmr18}. Following Kothari et
al.~\cite[Section~2.5 and Proposition~3.5]{kms19}, we use
independent samples of \(V\) and ask for the revenue available
above a threshold. Write \(R_i^{\rm raw}(y)\) for the best revenue
from offering item \(i\) alone at a price at least \(y\) in the original
units. Given \(i\), \(y\ge0\) and a tolerance \(0<t<1\), a query returns
\[
 R_i^{\rm raw}(y)=\sup_{p\ge y}p\Pr(V_i\ge p)
 \quad\text{and a price }p\ge y\text{ with }
 p\Pr(V_i\ge p)\ge(1-t)R_i^{\rm raw}(y).
\]
The first answer is exact. We ask for a price only when the
supremum is positive.

\Needspace{9\baselineskip}
\begin{corollary}\label{cor:queries}
For fixed \(0<\varepsilon<1\) and any failure probability
\(0<\alpha_{\rm fail}<1\), polynomially many samples and queries in \(m\)
and \(\log(1/\alpha_{\rm fail})\) suffice
to output, with probability at least \(1-\alpha_{\rm fail}\), a menu as in
Theorem~\ref{thm:menu}. For rational loss and failure probability
this gives a randomized PTAS if sampling, rounding and queries
take polynomial time and query answers are rational numbers of
polynomial bit length.
\end{corollary}

The queries let us choose a unit of revenue and price the items
in the upper tail. For the rest of the menu we estimate only the
probabilities of the rounded values. In estimating low-price
revenue we count a payment only when all values fall below
the tail threshold. This keeps the
quantity we estimate bounded even before we condition, so one
error bound applies to all candidate menus.

\begin{proof}
We use \(t=\varepsilon/64\) and change how we obtain the scale and the grid marginals.

\proofstep{Choosing the scale}\label{step:scale}%
Start at \(\sigma=\max_i R_i^{\rm raw}(0)\), returning exit if it is zero.
Double \(\sigma\) until \(\sum_i R_i^{\rm raw}(\sigma)\le\sigma\).
Each summand is at most the starting value, so \(\ceil{\log_2 m}\)
doublings suffice. At stopping, common prices below \(\sigma\)
earn at most \(\sigma\), and higher prices satisfy the same bound
by the \technique{union bound}. Thus \(\sigma\ge s_0\).
By~\eqref{eq:weights} in units of \(s_0\) the test passes for
\(\sigma\ge2R\). We start at or below \(R\), so \(\sigma\le4R\)
and \(r\ge1/4\). We use \(R_i(T)=R_i^{\rm raw}(\sigma T)/\sigma\) and,
when positive, divide the returned price by \(\sigma\).

\proofstep{Estimating the grid probabilities}\label{step:grid}%
There are \(n_{\rm int}=\ceil{1/t}\) intervals. In each interval
round as in Section~\ref{sec:objective}, using an extra symbol
for normalized values at least \(T\). Use the current grid size
\(J\) and price ceiling \(L\) to set the tolerance \(\zeta\) for
each cell probability and the number \(n_{\rm samp}\) of fresh
samples of \(V\) for this interval. Take
\[
 \zeta=\frac{t}{m(J+1)L},\qquad
 n_{\rm samp}=\ceil{\frac{\log(2n_{\rm int}m(J+1)/\alpha_{\rm fail})}{2\zeta^2}} .
\]
One may round the logarithm up in base two.
By \technique{Hoeffding's inequality} and a \technique{union bound},
with probability at least \(1-\alpha_{\rm fail}\) every marginal cell frequency
in every interval is within \(\zeta\) of its mean.
A \technique{maximal coupling} per coordinate bounds the total
variation error of each empirical product law by \(t/L\).
For every menu priced at most \(L\), set the payment to zero
whenever any extra symbol occurs. Its expectation changes by at most \(t\).

\proofstep{Transferring revenue in both directions}\label{step:transfer}%
Let \(\widehat\pi_T\) be the probability of no extra symbol under
the product of the empirical marginals. Use \(\widehat\pi_T\) and
the corresponding conditional marginals in~\eqref{eq:objective}.
Skip intervals with \(\widehat\pi_T=0\), returning exit if none remain.
Here \(\pi_T\) and \(X^\circ\) still refer to the true distribution
in Section~\ref{sec:interval}. On the event above,
\(\pi_T\ge1-1/T>t/L\) prevents any skip.
In~\eqref{eq:lower} transfer the discounted version of the
comparison menu \(M_0\) from that section to the
empirical grid before applying Lemma~\ref{lem:grid}. In~\eqref{eq:low}
transfer the expanded menu back before discounting. Each transfer
costs at most \(t\). Let \(\widehat Q\) be the largest empirical
optimum. Write \(c\) for the vector of cap bounds in a solution
attaining it and \(N_0\) for the resulting low-price menu after
expansion and discounting. Using \(r\ge1/4\) gives
\[
 \widehat Q\ge(1-25t)r,\qquad
 \pi_T\Rev_{X^\circ}(N_0)+H_T(c)
 \ge(1-t)\widehat Q-3t\ge(1-38t)r .
\]
The bit bound in Section~\ref{sec:algorithm} applies to the
empirical inputs. By~\eqref{eq:realize} the final revenue is at least
\((1-46t)R\ge(1-\varepsilon)R\).
\end{proof}

\Needspace{18\baselineskip}
\section{Compressing a Menu with a Price Ceiling}\label{sec:compression}

Suppose the seller already has a menu with a price ceiling.
Can the seller shorten it without giving away too much of any
one item? Recall that \(a_i(M)\) is the largest probability of
receiving \(i\) in any option of \(M\).

\begin{proposition}[Compressing a menu with a price ceiling]\label{prop:caps}
For every \(0<\beta,\delta<1\) there is a constant \(C=C(\beta,\delta)\)
such that for every \(m\), every vector \(V\) of independent
nonnegative, almost surely finite values, every \(L>0\) and every
finite menu \(M\) with prices in \([0,L]\), there is a menu \(N\) with prices in the
same interval satisfying
\[
 \Rev_V(N)\ge\Rev_V(M)-\beta L,\qquad
 a_i(N)\le a_i(M)+\delta\quad(i\in[m]).
\]
The menu has at most \((m+1)^C\) options, each involving at most
\(C\) items.
\end{proposition}

The bound is independent of the values and of the size of \(M\).
To apply Lemma~\ref{lem:grid} we need a bounded grid. We can
restrict attention to that grid if we set aside a small chance
of delivery to sell at the ceiling.

\begin{proof}[Proof of Proposition~\ref{prop:caps}]
We reserve a small probability of delivery to induce every buyer
with a sufficiently high value to pay the ceiling price.
Measure prices and values in units of \(L\). Take
\(t=\min\{\beta/8,\delta/2\}\) as both the discount and the
probability reserved for a sale at the ceiling.

First condition on all values being below \(1/t\). If this event
has positive probability, the values remain independent.
Round them down on a grid of step \(t^2/2\).
Transfer \(M\) to the grid, apply both parts of
Lemma~\ref{lem:grid} with price ceiling 1 and both tolerances
equal to \(t\), and transfer the resulting menu back.
By~\eqref{eq:discount} with discount \(t\), each transfer costs
at most \(2t\) in conditional revenue. The lemma costs \(3t\)
and raises each cap by at most \(t\).
If the event has probability zero we start with exit alone.

Let \(e_i\) denote the allocation that gives item \(i\) for sure.
For every option \((x,p)\) so obtained, including exit, offer
\[
 \big((1-t)x,(1-t)p\big)\quad\text{and}\quad
 \big((1-t)x+t e_i,1\big)\qquad(i\in[m]).
\]
Scaling preserves all choices and costs at most \(t\).
Adding the options at price 1
cannot lower a payment. If some \(v_i\ge1/t\), adding \(t e_i\)
to the buyer's favorite scaled option gives extra value at least 1.
The buyer therefore pays 1 by the tie rule.

Restoring the units, the revenue loss is at most \(8tL\) and
each cap increases by at most \(2t\). The grid size depends only
on \(t\), so the count in~\eqref{eq:reports} and the expansion in
Lemma~\ref{lem:grid} give polynomial size and bounded support.
Size grows by a factor of at most \(m+1\).
Each option gains at most one item.
\end{proof}

\end{document}